\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{array}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Partial MCSP is NP-hard for constant-depth AC0 circuits counted by gates or by wires},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\ACz}{\mathrm{AC}^0}
\newcommand{\K}{\mathrm{K}}
\newcommand{\Ex}{\mathbb{E}}
\newcommand{\Amp}{\mathrm{Amp}}
\newcommand{\Ch}{\mathrm{Ch}}
\newcommand{\Dec}{\mathrm{Dec}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dN}{d_{\mathrm{NW}}}
\newcommand{\mx}{m_{\oplus}}
\newcommand{\sw}{s_{\mathrm w}}
\newcommand{\Row}{\mathrm{Row}}
\newcommand{\Col}{\mathrm{Col}}
\newcommand{\lits}{\mathrm{lits}}
\newcommand{\cJ}{\mathcal J}
\newcommand{\wdt}{\mathrm{wd}}
\title{Partial MCSP is NP-hard for constant-depth AC0 circuits counted by gates or by wires}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
The partial Minimum Circuit Size Problem asks, given a truth table with undefined entries, $f\in\{0,1,*\}^N$, and a number $s$, whether a circuit of a given class of size at most $s$ agrees with $f$ on its defined entries. Under randomized reductions with one-sided error we prove: with size counted in gates, it is NP-hard for $\mathrm{AC}^0$ and majority circuits of every fixed depth $d\ge5$, and NP-hard to approximate within $(\log_2N)^{\kappa}$ for every fixed $0<\kappa<\alpha/2$; with size counted in wires, it is NP-hard to approximate within $(\log_2N)^{\alpha'}$ for every fixed $0\le\alpha'<\alpha$, for majority circuits of depth $d\ge5$ and $\mathrm{AC}^0$ circuits of depth $d\ge6$. Here $\alpha>0$ is the gap exponent of the source problem in Hirahara's NP-hardness proof for general circuits. On No instances, with probability $1-o(1)$, no circuit of symmetric gates of any depth within the stated size agrees with $f$ (for gates: each gate reads each literal and each earlier gate at most once). For wires we also prove a weak-agreement form and an average-case form with two-sided error. Finally, the lower bound on the description length of $f$ that the gate proof uses cannot by itself certify a gate gap above $O((\log_2N)^{\alpha/2})$ (with probability $1-o(1)$, on all but two fixed instances of the reduction).
\end{abstract}

\section{Introduction}

The Minimum Circuit Size Problem (MCSP) asks for the size of a smallest circuit that computes a function given by its truth table. Whether it is NP-hard is a central question of meta-complexity. For partial truth tables, in which some entries are left undefined, Hirahara proved NP-hardness for general circuits \cite{Hir22}, and he asked for the same for constant-depth circuits whose size is the number of gates \cite[Problem~8]{Hir23}. This note gives it for every fixed depth $d\ge5$, under randomized reductions. It also proves the statement with size counted in wires, for a larger range of approximation factors, together with an average-case form and a weak-agreement form.

A partial function is a string $f\in\{0,1,*\}^N$ with $N=2^q$, read as a map $\{0,1\}^q\to\{0,1,*\}$; a circuit $C$ on $q$ inputs \emph{agrees with} $f$ if $C(x)=f(x)$ for every $x\in f^{-1}(\{0,1\})$. For a circuit class $\mathcal C$ and a size measure, $\mathcal C$-$\mathrm{MCSP}^*$ asks, given $(f,s)$, whether some circuit of $\mathcal C$ of size at most $s$ agrees with $f$. It is \emph{NP-hard to approximate within a factor $g\ge1$} if it is NP-hard to tell apart the pairs $(f,s)$ for which some circuit of $\mathcal C$ of size at most $s$ agrees with $f$ from those for which none of size at most $g\cdot s$ does; we call them \emph{Yes instances} and \emph{No instances}. Hirahara proved that $\mathrm{MCSP}^*$ for general circuits is NP-hard under randomized polynomial-time reductions, and NP-hard to approximate within $(\log N)^{\alpha'}$ for some constant $\alpha'>0$ \cite[Theorem~8.5]{Hir22}. He noted that his results do not cover classes with unbounded fan-in gates, because a circuit of $s$ unbounded fan-in gates can need $s^2$ bits to encode \cite[Section~3]{Hir22}, and in a list of open problems he asked to prove that $\ACz$-Circuit-$\mathrm{MCSP}^*$ is NP-hard, with the size of an $\ACz$ circuit measured by the number of its gates \cite[Problem~8]{Hir23}. For other restricted models, Allender, Hellerstein, McCabe, Pitassi and Saks showed that the size of $\ACz_d$ circuits is hard to approximate for large enough $d$ under cryptographic assumptions \cite{AHMPS08}, and Ilango showed that minimizing depth-$d$ formulas is NP-hard under quasipolynomial-time randomized reductions for every constant $d\ge2$, and that $\mathrm{MCSP}^*$ is not in P under the Exponential Time Hypothesis \cite{Ilg20}.

\paragraph{Models.} An \emph{$\ACz$ circuit} on $q$ inputs has AND and OR gates of unbounded fan-in whose inputs are literals $x_i,\neg x_i$, the constants $0,1$, and other gates; its \emph{size} is the number of gates (literals and constants are free) and its \emph{depth} the largest number of gates on a path from an input to the output. A \emph{MAJ circuit} is the same with majority gates, which may also read the constants $0,1$, each any number of times. In every circuit here a gate reads each literal and each other gate at most once (only constants may repeat); $\ACz_d$ and $\mathrm{MAJ}_d$ denote circuits of depth at most $d$. A \emph{SYM circuit} has gates of the following kind: a gate $g$ reads a set $I_g$ of literals and earlier gates (each at most once) and outputs $h_g\big(\sum_{u\in I_g}u\big)$ for some $h_g\colon\{0,\dots,|I_g|\}\to\{0,1\}$. AND, OR, majority gates and unweighted threshold gates $[\sum_iy_i\ge k]$, also with constant inputs, $\mathrm{MOD}_m$ gates, and exact-threshold gates are SYM gates (constant inputs only shift the argument of $h_g$), so $\ACz$ and MAJ circuits are SYM circuits of the same size. (Reading each source at most once is needed: a symmetric gate that may read each input many times computes every function of its inputs.)

\paragraph{Size in wires.} The \emph{wire-size} of a circuit is the total number of inputs of its gates: every reading of a literal, a constant or a gate by a gate is one wire. In the statements about wire-size only, a SYM gate may read a source several times; it then outputs $h_g$ of the sum of its inputs counted with multiplicity, and each reading is a wire. This enlarges the class of circuits that the No sides exclude; the Yes circuits never read a literal or a gate twice. All majority gates in this note have an odd number of inputs. A circuit may have no gates; its output is then a literal or a constant, and its size, in gates or in wires, is $0$.

\begin{theorem}\label{thm:main}
Let $\alpha>0$ be the constant of Theorem~\ref{thm:source}. For every fixed $\kappa$ with $0<\kappa<\alpha/2$ there is a randomized polynomial-time many-one reduction that maps a CNF formula $\varphi$ to a pair $(f,s)$, $f\in\{0,1,*\}^N$, such that:
\begin{enumerate}[(Y)]
\item if $\varphi$ is satisfiable, then (with probability $1$) some $\ACz$ circuit of depth at most $5$ with at most $s$ gates agrees with $f$, and replacing each $\mathrm{AND}_t$ gate by $\mathrm{MAJ}(y_1,\dots,y_t,0^{t-1})$ and each $\mathrm{OR}_t$ gate by $\mathrm{MAJ}(y_1,\dots,y_t,1^{t-1})$ gives a MAJ circuit of depth at most $5$ with at most $s$ gates that agrees with $f$;
\item[(N)] if $\varphi$ is unsatisfiable, then with probability at least $1-2/|\varphi|$, no SYM circuit, of any depth, with at most $s\cdot(\log_2N)^{\kappa}$ gates agrees with $f$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:main}
Size measured by the number of gates, for every fixed $d\ge5$ and every fixed $0<\kappa<\alpha/2$, each of $\ACz_d$-$\mathrm{MCSP}^*$, $\mathrm{MAJ}_d$-$\mathrm{MCSP}^*$, and $\mathrm{MCSP}^*$ for circuits of depth at most $d$ with any mix of AND, OR, MAJ and $\mathrm{MOD}_m$ gates (each reading each nonconstant source once), is NP-hard to approximate within a factor $(\log_2N)^{\kappa}$ under randomized polynomial-time many-one reductions whose error is one-sided (only on unsatisfiable formulas). The exact versions are NP-hard under the same reductions.
\end{corollary}

For every fixed depth $d\ge5$, Corollary~\ref{cor:main} gives, under randomized reductions, the NP-hardness asked for in \cite[Problem~8]{Hir23}.

\paragraph{Scope.} The hardness is for \emph{partial} truth tables and \emph{randomized} reductions, as in \cite{Hir22}; this does not give NP-hardness of $\mathrm{MCSP}$ for total functions or under deterministic reductions. The depth is every fixed $d\ge5$; depths $3$ and $4$ are not covered. The constant $\alpha$ is not computed, and the statements hold for all sufficiently long $\varphi$ (shorter formulas are decided by brute force inside the reduction). The approximation factor is $(\log_2N)^{\kappa}$ for every fixed $0<\kappa<\alpha/2$; Proposition~\ref{prop:route} shows that on the instances $f_E$ of Section~\ref{sec:red}, for all sufficiently long $\varphi$ and with probability at least $1-2/|\varphi|$, a factor $(\log_2N)^{\kappa}$ with $\kappa>\alpha/2$ cannot be certified from the description-length bound used here alone.

\paragraph{Wires, weak agreement and the average case.} With size counted in wires, the same partial tables give every exponent below $\alpha$.

\begin{theorem}\label{thm:wires}
Let $\alpha>0$ be the constant of Theorem~\ref{thm:source}. For every fixed $\alpha'$ with $0\le\alpha'<\alpha$ and every fixed $\alpha''$ with $0<\alpha''<\alpha$ there is a randomized polynomial-time many-one reduction that maps a CNF formula $\varphi$ to a pair $(f,s)$, $f\in\{0,1,*\}^N$, such that, with size counted in wires:
\begin{enumerate}[(Y)]
\item if $\varphi$ is satisfiable, then (with probability $1$) some MAJ circuit of depth at most $5$ with at most $s$ wires agrees with $f$, and some $\ACz$ circuit of depth at most $6$ with at most $s$ wires agrees with $f$;
\item[(N)] if $\varphi$ is unsatisfiable, then with probability at least $1-2/|\varphi|$, no SYM circuit, of any depth, with at most $s\cdot(\log_2N)^{\alpha'}$ wires agrees with $f$, and every such circuit agrees with $f$ on at most a $\frac12+(\log_2N)^{-\alpha''}$ fraction of the defined entries of $f$.
\end{enumerate}
\end{theorem}

For a total truth table $f'\in\{0,1\}^N$, $N=2^q$, and a circuit $C$ on $q$ inputs let $\mathrm{err}_{f'}(C):=\Pr_x[C(x)\ne f'(x)]$ for uniform $x\in\{0,1\}^q$. The second clause of Theorem~\ref{thm:wires}(N) is a weak-agreement form: small circuits cannot even agree with $f$ on noticeably more than half of its defined entries. Theorem~\ref{thm:ave} is an average-case form for total tables: small circuits cannot compute $f'$ with error at most $\delta^*$.

\begin{theorem}\label{thm:ave}
Let $\alpha>0$ be the constant of Theorem~\ref{thm:source}. For every fixed $\alpha'$ with $0\le\alpha'<\alpha$ there is a randomized polynomial-time many-one reduction that maps a CNF formula $\varphi$ to a triple $(f',s,\delta^*)$, where $f'\in\{0,1\}^N$ is a total truth table and $\delta^*$ is an integer multiple of $1/N$, such that, with size counted in wires and with probability at least $1-3/|\varphi|$:
\begin{enumerate}[(Y)]
\item if $\varphi$ is satisfiable, some MAJ circuit $C$ of depth at most $5$ with at most $s$ wires has $\mathrm{err}_{f'}(C)\le\delta^*$, and so does some $\ACz$ circuit of depth at most $6$ with at most $s$ wires;
\item[(N)] if $\varphi$ is unsatisfiable, every SYM circuit $C$, of any depth, with at most $s\cdot(\log_2N)^{\alpha'}$ wires has $\mathrm{err}_{f'}(C)>\delta^*$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:wires}
Let size be the number of wires, and let $\mathcal C$ be one of the following classes: for a fixed $d\ge5$, $\mathrm{MAJ}_d$, or the circuits of depth at most $d$ with any mix of AND, OR, MAJ, $\mathrm{MOD}_m$ and unweighted threshold gates; for a fixed $d\ge6$, $\ACz_d$, or the circuits of depth at most $d$ with AND, OR and $\mathrm{MOD}_m$ gates. Under randomized polynomial-time many-one reductions, for every fixed $0\le\alpha'<\alpha$ and $0<\alpha''<\alpha$:
\begin{enumerate}[(a)]
\item $\mathcal C$-$\mathrm{MCSP}^*$ is NP-hard to approximate within $(\log_2N)^{\alpha'}$ (for $\alpha'=0$: the exact problem is NP-hard); moreover it is NP-hard to tell apart the pairs $(f,s)$ for which some circuit of $\mathcal C$ with at most $s$ wires agrees with $f$ from those for which every circuit of $\mathcal C$ with at most $s\cdot(\log_2N)^{\alpha'}$ wires agrees with $f$ on at most a $\frac12+(\log_2N)^{-\alpha''}$ fraction of its defined entries. The error of these reductions is one-sided (only on unsatisfiable formulas).
\item It is NP-hard to tell apart the triples $(f',s,\delta^*)$ for which some circuit $C$ of $\mathcal C$ with at most $s$ wires has $\mathrm{err}_{f'}(C)\le\delta^*$ from those for which every circuit $C$ of $\mathcal C$ with at most $s\cdot(\log_2N)^{\alpha'}$ wires has $\mathrm{err}_{f'}(C)>\delta^*$. The error of these reductions is two-sided.
\end{enumerate}
\end{corollary}

For $\alpha'=0$, part (b) says that the average-case problem AveMCSP of \cite[Definition~8.6]{Hir22} (given $f'$, $s$ and $\delta$, is there a circuit of size $s$ with $\mathrm{err}_{f'}(C)\le\delta$?), which is NP-hard for general circuits under randomized reductions \cite[Theorem~8.7]{Hir22}, is NP-hard under randomized reductions for these classes with size counted in wires. As the No sides of Theorems~\ref{thm:main}, \ref{thm:wires} and~\ref{thm:ave} allow any depth, Corollaries~\ref{cor:main} and~\ref{cor:wires} also hold for circuits of the same gates with no bound on the depth.

\paragraph{Scope of the wire statements.} Theorem~\ref{thm:wires} is for partial truth tables. Theorem~\ref{thm:ave} is for total ones, but it concerns circuits that may err on a $\delta^*$ fraction of the inputs; neither gives NP-hardness of $\mathrm{MCSP}$ for total functions. The depths are every fixed $d\ge5$ for majority circuits and every fixed $d\ge6$ for $\ACz$ circuits; smaller depths are not covered. As for gates, the reductions are randomized, $\alpha$ is not computed, and the statements hold for all sufficiently long $\varphi$.

\paragraph{Idea of the proof.} We use Hirahara's reduction \cite{Hir22} to $\mathrm{MCSP}^*$ from an NP-hard covering problem (CMMSA, Definition~\ref{def:cmmsa}: monotone formulas over weighted variables, and the question whether a light set of variables satisfies all of them); Section~\ref{sec:red} opens with a description of it in words. In short, each variable holds a random table, and each defined input of $f$ carries a secret bit that is shared, separately for every term of one formula, among the variables of that term, each share hidden by a value of that variable's encoded table. We change four things: the shares of a formula sit in one short block of the input (Benaloh--Leichter sharing: the shares of one term XOR to the secret bit); the error allowed in Hirahara's extraction step is $1/\lceil\Delta^\alpha\rceil$, of the order of the source's soundness error; the design blocks (the parts of the seed from which masks are read) are indexed by party; and each table is encoded by the XOR of $K=O(\log\log N)$ of its values along a random walk on a Cayley graph with small-bias generators, a code that can still be decoded from a good approximation while each encoded value needs only $K$ lookups. On the No side, a SYM circuit with $\Gamma$ gates has a description of about $\Gamma^2$ bits (each gate is given by the set of earlier gates and literals it reads, about $\Gamma$ bits per gate), so the description-length bound of the reduction becomes a gate bound of its square root. On the Yes side, the $K$ table lookups of every query read \emph{one} table, the concatenation of all hard tables of the witness, so each lookup costs $O(\sqrt{\text{total table size}})$ gates in depth $3$; computing addresses and the final parity adds two levels.

In the parameters of Section~\ref{sec:red}, $\Delta=\lfloor\log_2n_0\rfloor$ for a source formula of length $n_0$, $\gamma=\Delta^\alpha$ is the source's gap, $\theta$ its weight bound, $D$ the number of variables of each term of a source formula, and $\lambda$ the number of table bits per unit of weight. For wires the two sides meet at a different order. A SYM circuit with $W$ wires has a description of $O(W\log W)$ bits (each wire is given by its source, in about $\log W$ bits), so the No side gives $W=\Omega(\gamma\theta\lambda/\log\lambda)$, with no square root. On the Yes side each lookup in the table of a variable $k$, which has $2^{n_k}<2w(k)\lambda$ entries, costs $O(2^{n_k}/n_k)$ wires by Lupanov's division of a table into strips, above two levels that compute the address and decode it in one DNF; the parity is then a count by threshold gates (majority circuits, depth $5$) or a CNF (AND/OR circuits, depth $6$). Both sides are of order $\theta\lambda/\log\lambda$ up to the factors $K$ and $\gamma$, which gives every exponent below $\alpha$. The agreement bound and the average-case form need the samples to be uniform on the defined entries; for this every formula is given the same number of terms (Section~\ref{sec:red}). Theorem~\ref{thm:ave} then replaces the undefined entries by random bits, as in \cite[Theorem~8.7]{Hir22}.

Our second result says that the lower-bound method of the proof cannot certify a much larger gap. With probability $1-o(1)$, every SYM circuit that agrees with an instance $f_E$ built by the reduction has at least of the order of $\sqrt{\theta\lambda}$ gates, while some function that satisfies the description-length bound $\K_{\mathrm{tot}}>\gamma\theta\lambda/2$, the bound the No side proves for $f_E$, has a circuit with $O(\sqrt{\gamma\theta\lambda})$ gates; so a gap certified from that bound alone is $O(\sqrt\gamma)=O((\log_2N)^{\alpha/2})$. In the formal statement, $\K_{\mathrm{tot}}$ is defined in Section~\ref{sec:prelim}, and the instances $f_E$ and the parameters $\theta,\lambda$ in Section~\ref{sec:red}.

\begin{proposition}\label{prop:route}
Consider the instances $(f_E,s)$ built in Section~\ref{sec:red} (the branch in which every $\phi_j$ has a term and $\theta<w([n])$; the two fixed instances are not covered). With probability at least $1-2/|\varphi|$ over the reduction, whether or not $\varphi$ is satisfiable, every SYM circuit that agrees with $f_E$ has at least $(\frac{\sqrt3}2-o(1))\sqrt{\theta\lambda}$ gates, where $o(1)\to0$ as $|\varphi|\to\infty$; here $\theta,\lambda$ are the parameters of Section~\ref{sec:red}, and on satisfiable $\varphi$ of sufficiently large length the circuit of Lemma~\ref{lem:yes} has at most $7DK\sqrt{\theta\lambda}$ gates. Moreover, for every $q\ge1$ and every real $X$ with $1\le X\le 2^q-1$ there is a function $h\colon\{0,1\}^q\to\{0,1\}$ with $\K_{\mathrm{tot}}(h)>X$ that an $\ACz$ circuit of depth at most $3$ computes with at most $3\sqrt{X+1}+1$ gates.
\end{proposition}

Appendix~\ref{app:limit} proves it: a gap certified from $\K_{\mathrm{tot}}(f_E)>\gamma\theta\lambda/2$ alone is at most $(\sqrt6+o(1))\sqrt\gamma\le(\sqrt6+o(1))(\log_2N)^{\alpha/2}$; the proof of Theorem~\ref{thm:main} (Section~6) certifies a gap within a factor $O(\log\log N)$ of this ceiling.

\paragraph{Credit and priority.} The reduction is Hirahara's \cite[Lemma~8.3, Theorem~8.5]{Hir22} with these changes: Benaloh--Leichter sharing \cite{BL88} on the terms of each formula, placed in one block of the input, as in \cite[Lemma~6.1]{HN26}; an extraction error of the order of the source's soundness error, as in \cite[Claim~23]{HM23}, where one constant serves as both; design blocks indexed by party; and an XOR code along random walks on a Cayley graph with small-bias generators \cite{NN93}, whose list-size bound (Lemma~\ref{lem:LD}) is a short-seed form of \cite[Theorem~41]{IJK06}. Lemma~\ref{lem:lookup} is the depth-$3$ lookup of \cite[Theorem~1]{JS} in dual form; the order $2^{n/2}$ is Dan\v{c}\'{\i}k's \cite{Dan96}. The packing of Lemma~\ref{lem:merge} appears in the Lean library cslib-frontier \cite{CSL}. The wire lookups use Lupanov's strips \cite[Section~1.4.1]{Juk12}; the parity of a count by two levels of threshold gates is a form of \cite[Proposition~2.1]{HMPST93}; Theorem~\ref{thm:ave} follows the proof of \cite[Theorem~8.7]{Hir22}. Lemma~\ref{lem:PS} is a standard random-walk estimate. To our knowledge, Theorems~\ref{thm:main}, \ref{thm:wires} and~\ref{thm:ave} and Proposition~\ref{prop:route} have not been stated before.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Kolmogorov complexity.} Fix an optimal universal machine (it simulates every machine with an additive constant in program length). For strings $x,y$ and an oracle $A$, $\K^A(x\mid y)$ is the length of a shortest $A$-oracle program that outputs $x$ on input $y$; $\K(x\mid y)$ is the case of the empty oracle. For $\delta<\frac12$, $\K^A_\delta(x\mid w)$ is the minimum of $\K^A(y\mid w)$ over strings $y$ of length $|x|$ at Hamming distance at most $\delta|x|$ from $x$, and $\K^A_\delta(x)$ is the case of empty $w$ \cite[Definition~6.4]{Hir22}. A function $\{0,1\}^\ell\to\{0,1\}$ is identified with its truth table of length $2^\ell$. We use that fewer than $2^t$ strings $x$ have $\K(x\mid y)<t$, for every $y$ and every integer $t\ge1$ \cite[Fact~4.2]{Hir22}. A program $M$ \emph{defines a total function on $\{0,1\}^q$} if it halts on every $x\in\{0,1\}^q$ with output a bit. For $f\in\{0,1,*\}^{2^q}$, $\K_{\mathrm{tot}}(f)$ is the least length of a program that defines a total function on $\{0,1\}^q$ agreeing with $f$ on $f^{-1}(\{0,1\})$; for a total $f$ it is the length of a shortest evaluator of $f$. $H_2$ is the binary entropy function, and $\log$ without a base is $\log_2$.

\begin{definition}[{collective minimum monotone satisfying assignment (CMMSA), \cite[Definition~5.1]{Hir22}}]\label{def:cmmsa}
An instance is $(\Phi,w,\theta)$: monotone formulas $\Phi=(\phi_1,\dots,\phi_\nu)$ over the variables $[n]$, weights $w\colon[n]\to\mathbb{Z}_{\ge1}$ in unary, and $\theta\in\mathbb N$. For $B\subseteq[n]$ write $w(B)=\sum_{k\in B}w(k)$ and $\chi_B$ for its indicator vector. For $\tau\in(0,1]$ let $w_\tau(\Phi)$ be the least $w(B)$ over the sets $B$ with $\Pr_{j\in[\nu]}[\phi_j(\chi_B)=1]\ge\tau$ ($+\infty$ if there is no such $B$). This is the NP-hard source problem of Hirahara's proof; Theorem~\ref{thm:source} states the gap form we use.
\end{definition}

\begin{theorem}[{from the proof of \cite[Theorem~5.2]{Hir22}}]\label{thm:source}
There are constants $\alpha\in(0,1)\cap\mathbb Q$, $c\ge1$, $D\ge1$ and a deterministic polynomial-time algorithm that maps a CNF formula $\varphi$ of length $n_0$ to a CMMSA instance $(\Phi,w,\theta)$ such that, with $\Delta:=\lfloor\log_2n_0\rfloor$ and $\gamma:=\Delta^\alpha$, for all $n_0$ larger than a constant:
\begin{enumerate}[(i)]
\item $n_0\le n\le n_0^c$; $\nu\le n^c$ and $w(k)\le n^c$ for every $k$; every $\phi_j$ is a monotone DNF with at most $\Delta$ literals, each of whose terms consists of exactly $D$ distinct variables;
\item $\theta=D\nu$, and $w(B)\ge D\cdot|\{j:\phi_j(\chi_B)=1\}|$ for every $B\subseteq[n]$; hence $w_\tau(\Phi)\ge\tau\theta$ for every $\tau\in(0,1]$;
\item if $\varphi$ is satisfiable, some $T\subseteq[n]$ with $w(T)\le\theta$ has $\phi_j(\chi_T)=1$ for every $j$;
\item if $\varphi$ is unsatisfiable, every $B\subseteq[n]$ with $w(B)\le\gamma\theta$ has $\Pr_{j\in[\nu]}[\phi_j(\chi_B)=1]<\Delta^{-\alpha}$.
\end{enumerate}
\end{theorem}

Appendix~\ref{app:source} records how these parameters come out of Hirahara's proof \cite[pp.~16--18]{Hir22} at input length $n_0$; a reader who takes Theorem~\ref{thm:source} as given may skip it.

In words: $\Ch$ is a test that sees a seed $z$ and the bits $f_i(z_{S_i})$; the next lemma gives a set $B$ of indices such that replacing the bits outside $B$ by fresh random bits changes the test's acceptance probability by at most $\eps$, while each $f_i$ with $i\in B$ has a short description, up to a small error, relative to $\Ch$ and the design. It is used only in the proof of Lemma~\ref{lem:extract}.

\begin{lemma}[{\cite[Lemma~6.6]{Hir22}, with the design given to the decoder}]\label{lem:NW}
Let $a,\ell,\dN,m,\eps^{-1}$ be positive integers, let $\mathcal S=(S_1,\dots,S_m)$ be $\ell$-subsets of $[\dN]$, $f_1,\dots,f_m\colon\{0,1\}^\ell\to\{0,1\}$ and $\Ch\colon\{0,1\}^a\times\{0,1\}^{\dN}\times\{0,1\}^m\to\{0,1\}$. For $z\in\{0,1\}^{\dN}$ and $S\subseteq[\dN]$, $z_S$ is the restriction of $z$ to the coordinates in $S$, in increasing order. Let $m'$ be the largest number, over $\upsilon\in\{0,1\}^a$, of indices $i$ on which $\Ch(\upsilon,\cdot,\cdot)$ depends, $m'':=\max\{m',1\}$, and $\ell'=\max_i\K^{2^{O(\ell)}}(f_i)$, where $\K^t(x)$ is the length of a shortest program that outputs $x$ within $t$ steps. There is $B\subseteq[m]$ such that for every $i\in B$
\[\textstyle\K^{\Ch}_{\frac12-\frac{\eps}{2m''}}(f_i\mid\mathcal S)\le\sum_{j\in[m]\setminus\{i\}}2^{|S_i\cap S_j|}+a+O(\log(ma\dN(\ell'+1)/\eps)),\]
and for every $\upsilon\in\{0,1\}^a$, $|\Pr[\Ch(\upsilon,Z,X)=1]-\Pr[\Ch(\upsilon,Z,X')=1]|\le\eps$. Here $Z$ is uniform on $\{0,1\}^{\dN}$, $X_i=f_i(Z_{S_i})$, $X'_i=X_i$ for $i\in B$ and $X'_i$ is an independent uniform bit for $i\notin B$.
\end{lemma}

Appendix~\ref{app:no} explains how the proof of \cite[Lemma~6.6]{Hir22} gives this form and why the design is given to the decoder.

We also use designs \cite[Proposition~6.2]{Hir22}, families of sets with small pairwise intersections: for all sufficiently large $\ell$, every $m\le2^\ell$ and every $\rho$ with $1\le\rho\le\ell$ there are $\ell$-subsets $S_1,\dots,S_m$ of $[\dN]$ with $|S_i\cap S_j|\le\rho$ for $i\ne j$ and $\dN=O(e^{\ell/\rho}\ell^2/\rho)$, constructible in time $\mathrm{poly}(2^{\dN},m)$. We use $\rho=\lceil\ell/4\rceil$; Appendix~\ref{app:no} says why the range $\rho\le\ell$ is stated.

\paragraph{The walk code.} Let $G=(g_c)_{c\in\{0,1\}^{d_G}}$ be a family of $2^{d_G}$ elements of $\mathbb{Z}_2^{n'}$ (repetitions allowed); it is \emph{$\beta_G$-biased} if $|\Ex_c(-1)^{\langle u,g_c\rangle}|\le\beta_G$ for every $u\ne0$. For $K\ge1$ and $y=(v_0,c_1,\dots,c_{K-1})\in\{0,1\}^{n'+(K-1)d_G}$ put $a_0(y)=v_0$ and $a_i(y)=v_0\oplus g_{c_1}\oplus\dots\oplus g_{c_i}$. For $f\colon\mathbb{Z}_2^{n'}\to\{0,1\}$ and $\ell\ge n'+(K-1)d_G$, $\Amp(f)\colon\{0,1\}^\ell\to\{0,1\}$ is $y\mapsto\bigoplus_{i=0}^{K-1}f(a_i(y))$ applied to the first $n'+(K-1)d_G$ bits of $y$. So $\Amp(f)$ is the XOR of the values of $f$ along a walk of $K-1$ steps in $\mathbb{Z}_2^{n'}$ from $v_0$, with steps from $G$; Lemma~\ref{lem:LD} says that a description of a $(\frac12-\eps)$-approximation of $\Amp(f)$ gives a description of $f$ itself that is longer by at most $H_2(\delta)2^{n'}$ plus lower-order terms. (The walk length $K$, in italics, is unrelated to the Kolmogorov complexity $\K$.)

\begin{lemma}\label{lem:LD}
Let $0<\delta\le\frac12$ and $0<\eps\le\frac12$ with $\delta^{-1},\eps^{-1}\in\mathbb N$, let $G$ be $\delta/2$-biased and $K\ge1+2\lceil2\ln(1/\eps)/\delta\rceil$. For every oracle $A$, every string $w$ and every $f\colon\mathbb{Z}_2^{n'}\to\{0,1\}$,
\[\K^A(f\mid G,w)\le\K^A_{\frac12-\eps}(\Amp f\mid w)+H_2(\delta)2^{n'}+2\log_2(1/\eps)+O(n'+\log(\ell\,2^{d_G}K/(\eps\delta))).\]
\end{lemma}

\begin{lemma}\label{lem:bias}
If $2^{d_G}\ge2^{16}(n'+2)$, a family $(g_c)_{c\in\{0,1\}^{d_G}}$ of independent uniform elements of $\mathbb{Z}_2^{n'}$ is $\frac1{128}$-biased with probability at least $1-2^{-n'}$.
\end{lemma}

Both are proved in Appendix~\ref{app:walk}.

\section{The reduction}\label{sec:red}

\paragraph{The reduction in words.} The variables $k\in[n]$ of the CMMSA instance act as parties. Each party $k$ receives a uniformly random table $f_k$ of about $w(k)\lambda$ bits, encoded as $\hat f_k$ by the walk code of Section~\ref{sec:prelim}. An input $x=(j,z,\xi)$ of $f_E$ is a sample: the index $j$ of a formula $\phi_j$, a seed $z$, and a vector $\xi$. A secret bit $b$, the label of $x$, is XOR-shared among the variables of each term of $\phi_j$ (the shares of one term XOR to $b$), and each share sits in $\xi$ masked by one value of $\hat f_v$ at an argument read from $z$. So $b$ can be read off from $x$ by anyone who knows the tables of all variables of one term of $\phi_j$. Masks taken from one table repeat (for instance, at $z=0^{\dN}$ all masks of one party are equal), so the masks alone do not hide $b$ exactly; the No side uses that after the hybrid step of Lemma~\ref{lem:NW}, which replaces by fresh random bits the masks the extraction does not retain, $b$ is hidden whenever every term of $\phi_j$ contains such a fresh mask. The tables are fixed when the reduction builds $(f_E,s)$, so a circuit that agrees with $f_E$ may have them built in. Yes side (Section~\ref{sec:yes}): if a set $T$ of total weight at most $\theta$ satisfies every formula, a circuit with the tables of $T$ built in computes $b$ with $O(DK\sqrt{\theta\lambda})$ gates: $K$ lookups for each of the $D$ variables of a term, each costing $O(\sqrt{\theta\lambda})$ gates, as the tables of $T$ have fewer than $2\theta\lambda$ entries in all. No side (Section~\ref{sec:no}): the tables are random, so the parties whose masks the extraction retains for a program $M$ have total weight at most $(\frac43+o(1))|M|/\lambda$ (Lemma~\ref{lem:extract}); if $M$ still predicts $b$ well, these parties satisfy many formulas, by Theorem~\ref{thm:source}(iv) they are heavy, and so the program is long.

Let $\varphi$ have length $n_0$ and let $(\Phi,w,\theta)$ be the instance of Theorem~\ref{thm:source}, with $n,\nu,\Delta,\gamma,D$ as there and $w_{\max}=\max_kw(k)$. If some $\phi_j$ has no term, output the fixed No instance ($f$ = parity of $2$ bits, $s=0$; a circuit with $0$ gates computes a literal or a constant); this is correct because a formula with no term is never satisfied, so by Theorem~\ref{thm:source}(iii) $\varphi$ is unsatisfiable. If $\theta\ge w([n])$, output the fixed Yes instance ($f$ = the table of $x_1$ on one input, $s=0$); this is correct because then every formula has a term and is satisfied by $\chi_{[n]}$, while $w([n])\le\theta\le\gamma\theta$, so by Theorem~\ref{thm:source}(iv) $\varphi$ is satisfiable. From now on every formula has a term and $\theta<w([n])\le nw_{\max}$.

\paragraph{Equal numbers of terms.} Let $T^*$ be the largest number of terms of a formula $\phi_j$, or $2$ if that number is $1$. We repeat the first term of each $\phi_j$ until it has exactly $T^*$ terms and keep the name $\phi_j$; terms are indexed by occurrence, so the copies are different terms with the same variables. No value $\phi_j(\chi_B)$ changes, so Theorem~\ref{thm:source}(ii)--(iv) still hold; every term has exactly $D$ variables, and $\phi_j$ has exactly $DT^*\le\Delta$ literals counted with the copies (each $\phi_j$ had at most $\Delta$ literals, and $\Delta\ge2D$ for large $n_0$). Only Lemma~\ref{lem:unif} uses the equal numbers.

\paragraph{Parameters.} In orders of magnitude: $\alpha,c,D$ are constants; $\Delta=\Theta(\log n_0)$, $\gamma=\Delta^\alpha$ and $K=O(\log\Delta)$; $n,\nu,w_{\max},\theta,\lambda$ are polynomial in $n_0$, with $\lambda\ge n^4$; $\ell$, $\dN$ and $q$ are $O(\log n)$, and $N=\mathrm{poly}(n)$. Exactly:
\begin{itemize}[label=$\bullet$]
\item $\delta:=\frac1{64}$, $\beta_G:=\frac1{128}$, $\eps_x:=1/\lceil\Delta^\alpha\rceil$, $\eps:=\eps_x/(2\Delta)$, $K:=1+256\lceil\log_2(\eps^{-1})\rceil=O(\log\Delta)$ (here $\eps^{-1}=2\Delta\lceil\Delta^\alpha\rceil$ is an integer, so $K$ is computed exactly in polynomial time; $K\ge1+2\lceil128\ln(1/\eps)\rceil$ since $128\ln x\le128\log_2x$, which is what Lemma~\ref{lem:LD} needs with $\delta=\frac1{64}$);
\item $\lambda:=\max\{(n\nu)^2,\theta,(n\Delta w_{\max})^4\}$, so $\lambda\ge n^4$ and $\theta<w([n])\le\lambda^{1/4}$;
\item for $k\in[n]$: $n_k:=\lceil\log_2(w(k)\lambda)\rceil$ and $d_k:=16+\lceil\log_2(n_k+2)\rceil$, so $2^{n_k}<2w(k)\lambda$ and $d_k=O(\log\log n)$;
\item $\ell:=2\lceil\log_2(w_{\max}\lambda)\rceil$ (so $n_k+(K-1)d_k\le\ell$ for large $n$), $\rho:=\lceil\ell/4\rceil$, and a design $(S_{(k,p)})_{k\in[n],p\in[\Delta]}$ of $n\Delta\le2^\ell$ sets of size $\ell$ in $[\dN]$, $\dN=O(\ell)$, with pairwise intersections at most $\rho$; we take $\dN\ge4\ell$, adding coordinates that lie in no set if necessary (only the proof of Theorem~\ref{thm:ave} uses $\dN\ge4\ell$).
\end{itemize}
For each $k\in[n]$ the reduction picks a uniform $f_k\in\{0,1\}^{2^{n_k}}$ whose last $2^{n_k}-w(k)\lambda$ entries are $0$, viewed as $f_k\colon\{0,1\}^{n_k}\to\{0,1\}$, a family $G_k=(g_c)_{c\in\{0,1\}^{d_k}}$ of independent uniform elements of $\mathbb{Z}_2^{n_k}$, and puts $\hat f_k:=\Amp(f_k)\colon\{0,1\}^\ell\to\{0,1\}$ (walk code with $G_k$ and $K$).

\paragraph{Shares and positions.} For each $j$ fix an order on the pairs $(t,v)$ with $t$ a term of $\phi_j$ and $v\in t$; let $\pi_j(t,v)\in[\Delta]$ be the position of $(t,v)$ (there are at most $\Delta$ such pairs, the number of literals). Let $p_j(t,v)\in[\Delta]$ be the rank of $t$ among the terms of $\phi_j$ that contain $v$. For fixed $j$, distinct pairs $(t,v)$ give distinct pairs $(v,p_j(t,v))$.

\paragraph{The distribution $E$.} Pick $j\in[\nu]$, $b\in\{0,1\}$ and $z\in\{0,1\}^{\dN}$ uniformly. For every term $t$ of $\phi_j$ pick bits $r_{t,v}$ ($v\in t$) uniformly subject to $\bigoplus_{v\in t}r_{t,v}=b$, independently across terms. Let $\xi\in\{0,1\}^\Delta$ have $\xi_{\pi_j(t,v)}:=r_{t,v}\oplus\hat f_v(z_{S_{(v,p_j(t,v))}})$ and uniform independent bits at the remaining positions. Output $x:=(j,z,\xi)$, with $j-1$ written in $J:=\lceil\log_2\nu\rceil$ bits, and the label $b$. So $q:=|x|=J+\dN+\Delta=O(\log n)$ and $N:=2^q=\mathrm{poly}(n)$.

\emph{Example.} For illustration only (with small illustrative parameters), take $D=2$, $\Delta=4$ and a formula $\phi_j$ with the two terms $t=\{1,2\}$ and $t'=\{2,3\}$ (variables $1,2,3$ of $[n]$), the pairs ordered $(t,1),(t,2),(t',2),(t',3)$. Variable $2$ lies in two terms, so $p_j(t,2)=1$ and $p_j(t',2)=2$, and its two masks are read at the different parts $z_{S_{(2,1)}}$ and $z_{S_{(2,2)}}$ of $z$. With $r_{t,1}\oplus r_{t,2}=b$ and $r_{t',2}\oplus r_{t',3}=b$,
\[\xi=\big(r_{t,1}\oplus\hat f_1(z_{S_{(1,1)}}),\ r_{t,2}\oplus\hat f_2(z_{S_{(2,1)}}),\ r_{t',2}\oplus\hat f_2(z_{S_{(2,2)}}),\ r_{t',3}\oplus\hat f_3(z_{S_{(3,1)}})\big).\]
Whoever knows $f_1$ and $f_2$ (the design and the walk generators are fixed by the reduction) gets $b=\xi_1\oplus\xi_2\oplus\hat f_1(z_{S_{(1,1)}})\oplus\hat f_2(z_{S_{(2,1)}})$; knowing $f_2$ alone leaves one share of each term masked by a value of an unknown table.

Given the tables, $x$ determines $b$: $j$ and $z$ determine the masks $\hat f_v(z_{S_{(v,p)}})$, hence every $r_{t,v}$, hence $b$ as the XOR over any term. So $f_E(x):=b$ for $x$ in the support of $E$ and $f_E(x):=*$ otherwise is well defined, and it is computed in time $\mathrm{poly}(n)$. The reduction outputs $(f_E,s)$ with
\[s:=\big\lceil7DK\sqrt{\theta\lambda}\,\big\rceil\]
(see the count in the proof of Lemma~\ref{lem:yes}). For the statements about wires it outputs $(f_E,\sw)$ with
\[\sw:=\big\lceil(16DK+1)\,\theta\lambda/\log_2\lambda\,\big\rceil,\]
the least integer $s'$ with $\lambda^{s'}\ge2^{(16DK+1)\theta\lambda}$, which is found by comparing integers of $\mathrm{poly}(n)$ bits.

Let $\mathcal G$ be the event that $\K(f_{[n]}\mid\Psi)\ge\lambda w([n])-\lceil\log_2n\rceil$, where $f_{[n]}$ is the concatenation of all tables and $\Psi$ is a description of $(\Phi,w,\theta,G_1,\dots,G_n)$ and of the design $\mathcal S=(S_{(k,p)})$, and that every $G_k$ is $\beta_G$-biased. The tables are independent of $\Psi$, so by \cite[Fact~4.2]{Hir22} and Lemma~\ref{lem:bias}, $\Pr[\mathcal G]\ge1-1/n-\sum_k2^{-n_k}\ge1-2/n\ge1-2/n_0$.

\section{The No side}\label{sec:no}

\begin{lemma}\label{lem:extract}
Assume $\mathcal G$ (whether $\varphi$ is satisfiable or not). For every program $M$ that defines a total function on $\{0,1\}^q$ there is $B'\subseteq[n]$ with
\begin{enumerate}[(a)]
\item $\Pr_{(x,b)\sim E}[M(x)=b]\le\frac12+\frac12\Pr_{j\in[\nu]}[\phi_j(\chi_{B'})=1]+\eps_x$, and
\item $|M|\ge(\frac34-o(1))\,\lambda\, w(B')$,
\end{enumerate}
where $o(1)\to0$ as $n_0\to\infty$, uniformly in $M$.
\end{lemma}

The proof (Appendix~\ref{app:no}, with an overview) follows Hirahara's soundness argument; $B'$ is the set of parties whose masks the extraction of Lemma~\ref{lem:NW} retains. (The proof of (b) gives the constant $1-2H_2(\frac1{64})-o(1)>0.7677-o(1)$; we use $\frac34$.)

\begin{lemma}\label{lem:prog}
Assume $\mathcal G$ and that $\varphi$ is unsatisfiable. For all sufficiently large $n_0$, every program $M$ of length at most $\gamma\theta\lambda/2$ that defines a total function on $\{0,1\}^q$ has $\Pr_{(x,b)\sim E}[M(x)=b]\le\frac12+2\Delta^{-\alpha}<1$. In particular, $\K_{\mathrm{tot}}(f_E)>\gamma\theta\lambda/2$.
\end{lemma}

\begin{proof}
Take $B'$ from Lemma~\ref{lem:extract}. Then (b) gives $w(B')\le(\frac23+o(1))\gamma\theta<\gamma\theta$ for large $n_0$, so $\Pr_j[\phi_j(\chi_{B'})=1]<\Delta^{-\alpha}$ by Theorem~\ref{thm:source}(iv), and (a) gives $\Pr_E[M(x)=b]\le\frac12+\frac12\Delta^{-\alpha}+\eps_x\le\frac12+2\Delta^{-\alpha}$, which is below $1$ for large $n_0$. A program that defines a total function agreeing with $f_E$ has $\Pr_E[M(x)=b]=1$, so its length exceeds $\gamma\theta\lambda/2$.
\end{proof}

\begin{lemma}\label{lem:desc}
Every SYM circuit with $\Gamma\ge1$ gates on $q$ inputs whose output is a gate has a self-delimiting description of at most $\Gamma^2+4q\Gamma+2\lceil\log_2(\Gamma+1)\rceil+2\le(\Gamma+2q)^2+2\log_2(\Gamma+1)+4$ bits from which a fixed program, given $q$, evaluates it.
\end{lemma}

\begin{proof}
Delete every gate that is not an ancestor of the output; the output is then the only gate read by no gate, and a topological order $g_1,\dots,g_\Gamma$ can put it last. Write $\Gamma$ self-delimited ($2\lceil\log_2(\Gamma+1)\rceil+2$ bits), then for $i=1,\dots,\Gamma$ the incidence vector of $I_{g_i}$ over the $2q+i-1$ possible sources of $g_i$ (the $2q$ literals and $g_1,\dots,g_{i-1}$) and the value table $h_{g_i}$ ($|I_{g_i}|+1\le2q+i$ bits, a length known from the incidence vector). Gate $g_i$ takes at most $4q+2i-1$ bits, and $\sum_{i=1}^{\Gamma}(4q+2i-1)=\Gamma^2+4q\Gamma$.
\end{proof}

A circuit whose output is a literal or a constant has a description of $O(\log q)$ bits. With a fixed evaluator, a description of a circuit is a program of length at most its length plus a constant $C_1$ that defines a total function.

\begin{corollary}\label{cor:nogates}
Assume $\mathcal G$ and that $\varphi$ is unsatisfiable. Then every SYM circuit that agrees with $f_E$ has more than $(1-o(1))\sqrt{\gamma\theta\lambda/2}$ gates.
\end{corollary}

\begin{proof}
Let $X:=\gamma\theta\lambda/2$; by Lemma~\ref{lem:prog}, $\K_{\mathrm{tot}}(f_E)>X$ for large $n_0$. Let a SYM circuit with $\Gamma$ gates agree with $f_E$. If its output is a literal or a constant, its program has $O(\log q)<X$ bits, impossible. Otherwise $(\Gamma+2q)^2+2\log_2(\Gamma+1)+4+C_1>X$ by Lemma~\ref{lem:desc}. If $\Gamma\ge X$ the claim holds, as $X\ge1$. Otherwise $\log_2(\Gamma+1)=O(\log\lambda)$ (note $X\le\lambda^2$), so $\Gamma+2q>\sqrt{X-O(\log\lambda)}$; since $X\ge\lambda/2\ge n^4/2$ and $q=O(\log n)$, $\Gamma>(1-o(1))\sqrt X$.
\end{proof}

For wires, Lemma~\ref{lem:desc} is replaced by Lemma~\ref{lem:wdesc} (Appendix~\ref{app:ave}): a SYM circuit with $W\ge1$ wires whose output is a gate has a description of at most $W(\lceil\log_2(W+2q+3)\rceil+8)+7$ bits. With Lemma~\ref{lem:prog} it gives Corollary~\ref{cor:nowires} (Appendix~\ref{app:ave}): under $\mathcal G$, for unsatisfiable $\varphi$ and large $n_0$, no SYM circuit with at most $\gamma\theta\lambda/(4\log_2\lambda)$ wires agrees with $f_E$.

\section{The Yes side in depth five}\label{sec:yes}

\begin{lemma}\label{lem:yes}
If $\varphi$ is satisfiable, then for every choice of the tables $f_k$ and the families $G_k$ there is an $\ACz$ circuit of depth at most $5$ with at most $s$ gates that agrees with $f_E$, for all large $n_0$.
\end{lemma}

\emph{Sketch.} For each of the $D$ variables of one term $t_j\subseteq T$ of $\phi_j$ and each of the $K$ walk steps, the circuit computes the address, in the merged table $F$ of Lemma~\ref{lem:merge}, of the table value that the walk code needs, and looks it up as in Lemma~\ref{lem:lookup} (levels 1 to 3, with the last AND of the lookup merged into level 4); levels 4 and 5 output the parity of the $DK$ looked-up bits and the $D$ masked share bits, which is the label. The lookups cost at most $3DK\cdot2^{L/2}<6DK\sqrt{\theta\lambda}$ gates and all other gates number $o(\sqrt{\theta\lambda})$. The two lemmas and the proof are in Appendix~\ref{app:yes}.

\section{Proof of the main theorem and its corollary}

Fix $\kappa\in(0,\alpha/2)$. Below a length $n^*(\kappa)$, chosen below and at least the constant of Theorem~\ref{thm:source}, the reduction decides $\varphi$ by brute force and outputs the fixed Yes or No instance of Section~\ref{sec:red}. Otherwise it runs Section~\ref{sec:red}; it runs in polynomial time because $\nu,n,w,\lambda,N$ are polynomial in $n_0$ and $\dN=O(\log n)$.

(Y) By Lemma~\ref{lem:yes}, with the MAJ simulations $\mathrm{AND}_t=\mathrm{MAJ}_{2t-1}(y,0^{t-1})$ and $\mathrm{OR}_t=\mathrm{MAJ}_{2t-1}(y,1^{t-1})$ ($t\ge1$ after the replacement of gates without inputs), which keep the gate count and the depth.

(N) On $\mathcal G$, which has probability at least $1-2/n_0$, Corollary~\ref{cor:nogates} gives more than $(1-o(1))\sqrt{\gamma\theta\lambda/2}$ gates for every SYM circuit agreeing with $f_E$. Since $s\le7DK\sqrt{\theta\lambda}+1$, the ratio of the two is at least $(1-o(1))\sqrt\gamma/(7\sqrt2DK)$. Here $\sqrt\gamma=\Delta^{\alpha/2}$, $K=O(\log\Delta)$, $D$ is a constant, and $\log_2N=q=J+\dN+\Delta=O(\log n)=O(\log n_0)$ while $\Delta=\lfloor\log_2n_0\rfloor$. Hence the ratio exceeds $(\log_2N)^{\kappa}$ for all $n_0\ge n^*(\kappa)$, for a suitable $n^*(\kappa)$.

For Corollary~\ref{cor:main}: a circuit of depth at most $5$ has depth at most $d$, and $\ACz_d$, $\mathrm{MAJ}_d$ and mixed circuits, whose gates read each nonconstant source once, are SYM circuits of the same size; so the Yes instances of the theorem are Yes instances of each gap problem and the No instances are No instances. The exact problems are NP-hard because the gap problem reduces to them with the same threshold. \qed

\section{Open questions}

\begin{enumerate}
\item Depth $3$ and $4$. The circuit of Lemma~\ref{lem:yes} spends level $1$ on the address clauses, levels $2$ to $4$ on the depth-$3$ lookup and level $5$ on the parity; a depth-$2$ lookup needs $2^{L}/O(L)$ gates for most tables, and folding the XOR of the $K$ lookups into the table multiplies the lookup bound of Lemma~\ref{lem:lookup} by $2^{(K-1)d_{\max}/2}=(\log N)^{\omega(1)}$. Is $\ACz_3$-$\mathrm{MCSP}^*$ NP-hard, in gates or in wires?
\item A larger exponent for gates. By Proposition~\ref{prop:route}, it needs a No argument stronger than $\K_{\mathrm{tot}}(f_E)>\gamma\theta\lambda/2$, or a source with a larger gap $\gamma$.
\item Total functions and deterministic reductions, open as for general circuits.
\end{enumerate}

\appendix

\section{Derivation of the source theorem}\label{app:source}

This appendix records how the parameters stated in Theorem~\ref{thm:source} come out of Hirahara's proof \cite[pp.~16--18]{Hir22} at input length $n_0$. That proof starts from the PCP of \cite[Lemma~5.3]{Hir22} for SAT, with the constant $\beta:=\frac12$ chosen here, written as a constraint system: a CNF $\varphi$ is mapped to constraints $C_1,\dots,C_\nu$ on variables $x$ that take values in an alphabet $\Sigma$, each constraint reading exactly $D=O(1)$ of the variables; if $\varphi$ is satisfiable, some assignment satisfies every constraint, and if $\varphi$ is unsatisfiable, no assignment satisfies more than a fraction $\delta_{\mathrm P}$ of them (the soundness error). The alphabet has $|\Sigma|\le C\delta_{\mathrm P}^{-A}$ for constants $A,C$. The CMMSA variables are the pairs $V_{x,e}$, read `$x$ takes the value $e\in\Sigma$', and $\mathrm{rd}(x)$ denotes the set of constraints that read $x$.

\emph{Parameters.} The soundness is then chosen from the degree parameter, here $\Delta=\lfloor\log_2n_0\rfloor$: $\delta_{\mathrm P}:=1/\lceil\Delta^{\eta}\rceil$ for a fixed rational $0<\eta<1/(AD)$, so that $D|\Sigma|^D\le D(2^AC)^D\Delta^{\eta AD}\le\Delta$ (as $\lceil\Delta^\eta\rceil\le2\Delta^\eta$) and $\delta_{\mathrm P}\ge2^{-(\log n_0)^{1/2}}$ for large $n_0$. Each constraint $C_j$ reads exactly $D$ variables, $\phi_j=\bigvee_{r\in C_j^{-1}(1)}\bigwedge_{x\in\mathrm{dom}(r)}V_{x,r(x)}$ has at most $D|\Sigma|^D\le\Delta$ literals, $w(x,e)=|\mathrm{rd}(x)|$ and $\theta=\nu D$.

\emph{Property (iv).} Let $0<\alpha<\min\{1,\eta/(2D+1)\}$ be rational, $g=\Delta^\alpha$, $\tau=\Delta^{-\alpha}$, and suppose $w(B)\le g\theta$ and $\Pr_j[\phi_j(\chi_B)=1]\ge\tau$. With $A(x)=\{e:V_{x,e}\in B\}$, the count given for (ii) below reads $\sum_j\sum_{x\in\mathrm{dom}(C_j)}|A(x)|=w(B)\le gD\nu$, and $\phi_j(\chi_B)=1$ means that some accepting local assignment $r$ of $C_j$ has $r(x)\in A(x)$ for all $x\in\mathrm{dom}(C_j)$. So by Markov's inequality at least $\tau\nu/2$ of the satisfied constraints have $\sum_{x\in\mathrm{dom}(C_j)}|A(x)|\le2gD/\tau$, hence every $|A(x)|\le2gD/\tau$ there. Choosing for each $x$ a uniform element of $A(x)$ (arbitrary if empty) satisfies such a constraint with probability at least $(\tau/(2gD))^D$, so some assignment satisfies at least $(\tau/2)(\tau/(2gD))^D=\Delta^{-(2D+1)\alpha}/(2(2D)^D)>\delta_{\mathrm P}$ of the constraints for all large $n_0$, contradicting the soundness $\delta_{\mathrm P}$ when $\varphi$ is unsatisfiable; this gives (iv). Every rational $\alpha$ with $0<\alpha<\min\{1,\eta/(2D+1)\}$ serves for both gap and soundness. The number $\nu$ of constraints is $2^{O(\log n_0)}$ and $w\le\nu$.

\emph{Property (iii).} If $\varphi$ is satisfiable, an assignment $a$ that satisfies every constraint gives $T=\{V_{x,a(x)}: \mathrm{rd}(x)\ne\emptyset\}$ with $w(T)=\sum_x|\mathrm{rd}(x)|=D\nu=\theta$, and $\phi_j(\chi_T)=1$ for every $j$, as the restriction of $a$ to $\mathrm{dom}(C_j)$ is an accepting local assignment.

\emph{Property (ii) and the padding.} With $A(x)=\{e:V_{x,e}\in B\}$, $w(B)=\sum_x|\mathrm{rd}(x)||A(x)|=\sum_j\sum_{x\in\mathrm{dom}(C_j)}|A(x)|$, and if $\phi_j(\chi_B)=1$ then $A(x)\ne\emptyset$ for all $D$ variables $x$ of $C_j$. We delete the variables of weight $0$ (they occur in no formula) and add $n_0$ variables of weight $1$ that occur in no formula; this changes none of (ii)--(iv) (for a set $B$ that contains added variables, the count above applies to its restriction to the original variables, and the added variables only increase $w(B)$) and gives $n\ge n_0$. Formulas with no term are possible only if $\varphi$ is unsatisfiable (by (iii)); the reduction of Section~\ref{sec:red} treats them separately.

\section{The walk code}\label{app:walk}

\begin{lemma}[parity sampling]\label{lem:PS}
Let $G$ be $\beta_G$-biased in $\mathbb{Z}_2^{n'}$, $h\colon\mathbb{Z}_2^{n'}\to[-1,1]$ and $\mu=\Ex_vh(v)$. For uniform $y$ and every $K\ge1$, $\big|\Ex_y\prod_{i=0}^{K-1}h(a_i(y))\big|\le(|\mu|+2\beta_G)^{\lfloor(K-1)/2\rfloor}$ (a zeroth power is $1$).
\end{lemma}

\begin{proof}
Work in $L^2(\mathbb{Z}_2^{n'})$ with $\langle x,y\rangle=\Ex_vx(v)y(v)$. Let $(Wx)(v)=\Ex_cx(v\oplus g_c)$ and $M_h$ be multiplication by $h$, so $\|M_h\|\le1$. $W$ is self-adjoint, $W\mathbf 1=\mathbf 1$, and each character $\chi_u$ is an eigenvector with eigenvalue $\Ex_c(-1)^{\langle u,g_c\rangle}$; so $\|Wx\|\le\beta_G\|x\|$ for $x\perp\mathbf1$. For $K=1$ the bound is $1$. For $K\ge2$, summing out $c_{K-1},\dots,c_1,v_0$ in turn gives $\Ex_y\prod_ih(a_i(y))=\langle h,Yh\rangle$ with $Y=W(M_hW)^{K-2}$, which has $K-1$ factors $W$; so the left side is at most $\|Y\|$. Grouping $Y$ as $(WM_hW)M_h(WM_hW)M_h\cdots$ shows $\lfloor(K-1)/2\rfloor$ disjoint factors $WM_hW$, the rest of norm at most $1$. For any $x$ write $Wx=c\mathbf1+y$ with $|c|\le\|x\|$, $y\perp\mathbf1$, $\|y\|\le\beta_G\|x\|$. Then $WM_hWx=cWh+WM_hy$, $\|Wh\|=\|\mu\mathbf1+W(h-\mu\mathbf1)\|\le|\mu|+\beta_G$ and $\|WM_hy\|\le\beta_G\|x\|$, so $\|WM_hW\|\le|\mu|+2\beta_G$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:LD}]
Fix a string $g'$ of length $2^\ell$, let $\mathcal F$ be the set of $f$ such that $\Amp f$ agrees with $g'$ on at least a $\frac12+\eps$ fraction of $\{0,1\}^\ell$, and let $Q=|\mathcal F|$. With $c_f=(-1)^{\Amp f}$ and $u=(-1)^{g'}$ as vectors with the uniform inner product, $\langle c_f,u\rangle\ge2\eps$ for $f\in\mathcal F$, so by Cauchy--Schwarz $4\eps^2Q^2\le\|\sum_{f\in\mathcal F}c_f\|^2=\sum_{f,f'\in\mathcal F}\langle c_f,c_{f'}\rangle$. $\Amp$ is linear over $\mathrm{GF}(2)$, so $\langle c_f,c_{f'}\rangle=\Ex_y\prod_ih(a_i(y))$ with $h=(-1)^{f\oplus f'}$ and $\mu=1-2\,\mathrm{dist}(f,f')$ (bits of $y$ beyond the walk input do not matter). If $\mathrm{dist}(f,f')\in[\delta,1-\delta]$ then $|\mu|+2\beta_G\le1-2\delta+\delta=1-\delta$ and Lemma~\ref{lem:PS} gives $|\langle c_f,c_{f'}\rangle|\le(1-\delta)^{\lceil2\ln(1/\eps)/\delta\rceil}\le\eps^2$. For each $f$ at most $2\sum_{i<\delta2^{n'}}\binom{2^{n'}}{i}\le2\cdot2^{H_2(\delta)2^{n'}}$ strings $f'$ are at distance below $\delta$ or above $1-\delta$, each pair contributing at most $1$. So $4\eps^2Q^2\le2\cdot2^{H_2(\delta)2^{n'}}Q+\eps^2Q^2$, i.e.\ $Q\le\frac{2}{3\eps^2}2^{H_2(\delta)2^{n'}}$. Given $G$ and the integers $(n',d_G,K,\ell,\eps^{-1},\delta^{-1})$, $\mathcal F$ is computable from $g'$ without the oracle. So $f$ is described by: these integers and the index of $f$ in $\mathcal F$ (in a fixed order), self-delimited, followed by a shortest $A$-oracle program, given $w$, for some $g'$ within distance $(\frac12-\eps)2^\ell$ of $\Amp f$. The index is written in $\lceil\log_2(\frac2{3\eps^2}2^{H_2(\delta)2^{n'}})\rceil\le H_2(\delta)2^{n'}+2\log_2(1/\eps)+1$ bits, a length computed from the integers, and the delimiters and integers $O(n'+\log(\ell2^{d_G}K/(\eps\delta)))$.
\end{proof}

For $n',d_G\ge1$ this proof gives the last term of Lemma~\ref{lem:LD} as $O(\log(n'd_GK\ell/(\eps\delta)))$; the form stated suffices here.

\begin{proof}[Proof of Lemma~\ref{lem:bias}]
For fixed $u\ne0$ the $2^{d_G}$ values $(-1)^{\langle u,g_c\rangle}$ are independent uniform signs, so by Hoeffding's inequality their mean exceeds $\frac1{128}$ in absolute value with probability at most $2\exp(-2^{d_G}/(2\cdot128^2))\le2e^{-2(n'+2)}<2^{-2n'}$. A union bound over the $2^{n'}-1$ nonzero $u$ gives failure probability below $2^{-n'}$.
\end{proof}

\section{Proof of the extraction lemma}\label{app:no}

\paragraph{The form of Lemma~\ref{lem:NW}.} The proof of \cite[Lemma~6.6]{Hir22} gives the statement of Lemma~\ref{lem:NW}: its reconstruction reads the sets $S_j$ (to place $z_{S_i}$ and to read the overlap tables), which $\mathcal S$ supplies, and when $m'=0$ the second property holds for every $B$ (take $B=\emptyset$). The overlap tables are advice of length $\sum_{j\ne i}2^{|S_i\cap S_j|}$; for an index $j$ whose coordinate the hybrid replaces by a fixed fresh bit, the table is the constant table with that bit, so the decoder needs no list of the replaced indices and the length is unchanged. Hirahara's last step replaces the random choices of the reconstruction (the coordinates of $Z$ outside $S_i$, the fresh bits and the predictor's coins) by the output of a pseudorandom generator \cite[Fact~6.5]{Hir22} secure against oracle programs of length $N_g=\mathrm{poly}(\ell',m,\dN,a,1/\eps)$, $N_g>2m''/\eps$, that test whether the reconstruction is $(\frac12-\frac{\eps}{2m''})$-close to $f_i$ (programs of length at most $\ell'$ for all of $f_1,\dots,f_m$, run for $2^{O(\ell)}$ steps, the hybrid's replacement indicators and the predictor's sign are part of the test, which so computes the overlap tables from the candidate random choices; all of this fits in the length $N_g$). Here the test reads $\mathcal S$ as well as $\Ch$, so we apply Fact~6.5 to the oracle that answers queries to $\Ch$ and to the bits of $\mathcal S$. That generator is computable in finitely many steps with access to this oracle, which the decoder simulates with its oracle $\Ch$ and its input $\mathcal S$; so a seed of $O(\log N_g)$ bits, $N_g$ itself, $i$, $\upsilon$, the predictor's sign and the overlap tables describe an approximation of $f_i$, which gives the bound. The statement in \cite{Hir22} bounds $\K^{\Ch}_{\frac12-\frac{\eps}{2m'}}(f_i)$ without $\mathcal S$, and in that form it can fail. Take $m=a=1$, $\eps=\frac13$, $\dN=3r$, $\ell=2r$ and $\Ch(\upsilon,z,y)=[y_1=z_2\oplus z_5\oplus\dots\oplus z_{3r-1}]$. Each of the $2^r$ sets $S_1$ that contain $3i-1$ and exactly one of $3i-2,3i$ for every $i\le r$, with $f_1$ the parity of the coordinates $3i-1$ of $z_{S_1}$, forces $1\in B$ (true masks are accepted with probability $1$, fresh ones with probability $\frac12$). These $2^r$ functions $f_1$ are distinct parities on $\{0,1\}^{2r}$; a string within relative distance $\frac13$ of a parity has correlation at least $\frac13$ with it, so by Parseval it is that close to at most $9$ of them; each $f_1$ has a description of $O(r)$ bits, so $\ell'=O(r)$, while the bound would give each a description of $O(\log r)$ bits relative to the one oracle $\Ch$.

\paragraph{Two remarks on the quoted statements.} In Lemma~\ref{lem:NW}, \cite{Hir22} lets the program in the definition of $\K^t$ output one bit on request; outputting all of $x$ works as well here: only $\ell'\le2^\ell+O(\ell)$ is used, by printing the table. For designs, \cite[Proposition~6.2]{Hir22} is stated for all sufficiently large $\ell,m,\rho$; for $\rho>\ell^2$ the bound on $\dN$ would fall below $\ell$, so we quote it for $\rho\le\ell$, where a greedy choice proves it: a uniform $\ell$-subset of $[\dN]$ meets a fixed one in at least $\rho+1$ points with probability at most $(e\ell^2/((\rho+1)\dN))^{\rho+1}\le e^{-\ell}$ once $\dN\ge e^{1+\ell/\rho}\ell^2/\rho$.

\paragraph{Proof of Lemma~\ref{lem:extract}.} \emph{Overview.} From $M$ we build a checker $\Ch$ that runs $M$ on a sample whose masks are supplied as an extra input $Y$. Lemma~\ref{lem:NW} applied to $\Ch$ gives a set $B$ of pairs (party, rank), the pairs the extraction retains (membership does not assert that $M$ uses that mask): outside $B$ the masks can be replaced by fresh random bits at a cost of $\eps_x$ in the success probability, which gives (a). For each pair in $B$ the lemma gives a short description of an approximation of $\hat f_k$, which Lemma~\ref{lem:LD} turns into a short description of $f_k$; as the tables are random (event $\mathcal G$), these descriptions can be short only if $M$ is long, which gives (b).

Let $M$ define a total function on $\{0,1\}^q$. The advice $\upsilon$ consists of $b$, $j$ and the vector $\sigma\in\{0,1\}^\Delta$ with $\sigma_{\pi_j(t,v)}=r_{t,v}$ and the fill bits elsewhere, padded to a fixed length $a=1+J+\Delta$. Index the design by $m:=n\Delta$ pairs $(k,p)$ with functions $f_{(k,p)}:=\hat f_k$ and sets $S_{(k,p)}$. The checker $\Ch(\upsilon,Z,Y)$, for $Y\in\{0,1\}^{m}$, forms $\xi$ by $\xi_{\pi_j(t,v)}=\sigma_{\pi_j(t,v)}\oplus Y_{(v,p_j(t,v))}$ and $\xi_{\pi'}=\sigma_{\pi'}$ at the other positions $\pi'$, and outputs $[M(j,Z,\xi)=b]$ (and $0$ on advice with $j\notin[\nu]$). It is computable from $M$ and $\Psi$ and is total. With $Y=X$ the true masks, $\Ch(\upsilon,Z,X)=[M(x)=b]$ for $(x,b)$ drawn from $E$ given $\upsilon,Z$; so $\Pr_E[M(x)=b]=\Ex_\upsilon\Pr_Z[\Ch(\upsilon,Z,X)=1]$. $\Ch(\upsilon,\cdot,\cdot)$ depends on at most $m'\le\Delta$ coordinates of $Y$.

Apply Lemma~\ref{lem:NW} with the design $\mathcal S$ and error $\eps_x$ ($\eps_x^{-1}\in\mathbb N$) and let $B\subseteq[n]\times[\Delta]$ be its set and $B'=\{k:(k,p)\in B\text{ for some }p\}$.

\emph{(a)} By the second property, $\Pr_E[M(x)=b]\le\Ex_\upsilon\Pr[\Ch(\upsilon,Z,X')=1]+\eps_x$. Fix $j$ with $\phi_j(\chi_{B'})=0$ and fix $Z$. Positions $\pi_j(t,v)$ whose index $(v,p_j(t,v))$ lies outside $B$ carry $r_{t,v}$ shifted by a fresh uniform bit $X'_{(v,p_j(t,v))}$, so they are uniform; this covers every $v\notin B'$. The other positions (possible only for $v\in B'$) carry $r_{t,v}$ shifted by a bit fixed by $Z$; the fill bits are uniform. Every term $t$ of $\phi_j$ has a variable outside $B'$ (as $\phi_j$ is a monotone DNF and $\phi_j(\chi_{B'})=0$, no term lies inside $B'$), so in each term the bits $r_{t,v}$ that are not masked by a fresh bit are fewer than $|t|$ bits of an XOR sharing of $b$, hence uniform whatever $b$ is; given $b$ the sharings of distinct terms are independent, so these bits of all terms together are uniform and independent of $b$. Given $j,Z$, the positions masked by fresh bits are jointly uniform and independent of $b$, of the shares and of the other positions. Hence $\xi$ is independent of $b$ given $j,Z$, and $\Pr[M(j,Z,\xi)=b]=\frac12$. For $j$ with $\phi_j(\chi_{B'})=1$ the probability is at most $1$. This gives (a).

\emph{(b)} \emph{Step 1 (Lemma~\ref{lem:NW}).} Let $(k,p)\in B$. The sum in Lemma~\ref{lem:NW} is at most $n\Delta2^\rho\le n\Delta2^{\ell/4+1}\le2\sqrt2\,n\Delta\sqrt{w_{\max}\lambda}\le2\sqrt2\lambda^{3/4}$ (even $2\lambda^{3/4}$, as $\ell$ is even, so $\rho\le\ell/4+1/2$; using $(n\Delta w_{\max})^4\le\lambda$); $a=O(\log n)$; and $\ell'\le2^\ell+O(\ell)$, so the logarithmic term is $O(\log\lambda)$. Since $\eps=\eps_x/(2\Delta)\le\eps_x/(2m'')$ and $\mathcal S$ is computable from $\Psi$, $\K^{\Ch}_{\frac12-\eps}(\hat f_k\mid\Psi)\le\K^{\Ch}_{\frac12-\eps_x/(2m'')}(\hat f_k\mid\mathcal S)+O(1)=O(\lambda^{3/4})$.

\emph{Step 2 (decoding the walk code).} Under $\mathcal G$, $G_k$ is $\frac1{128}=\delta/2$-biased, and $K\ge1+2\lceil2\ln(1/\eps)/\delta\rceil$ (Section~\ref{sec:red}) with $\eps^{-1}=2\Delta\lceil\Delta^\alpha\rceil$ and $\delta^{-1}=64$ integers; Lemma~\ref{lem:LD} with oracle $\Ch$ and $w=\Psi$ (from which $G_k$ is read with $O(\log n)$ bits) gives
\[\K^{\Ch}(f_k\mid\Psi)\le O(\lambda^{3/4})+H_2(\tfrac1{64})2^{n_k}+O(\log\lambda)\le0.2323\,w(k)\lambda+O(\lambda^{3/4}),\]
using $2^{n_k}<2w(k)\lambda$ and $H_2(\frac1{64})<0.11612$.

\emph{Step 3 (all of $B'$ together).} Concatenating these descriptions over $k\in B'$, each self-delimited and preceded by its index $k$ ($O(\log\lambda)$ bits per $k$, and each $w(k)\ge1$), gives $\K^{\Ch}(f_{B'}\mid\Psi)\le\frac14\lambda w(B')$ for large $n_0$, where $f_{B'}$ encodes the pairs $(k,f_k)$, $k\in B'$.

\emph{Step 4 (removing the oracle).} As $\Ch$ is computable from $M$ and $\Psi$, $\K(f_{B'}\mid\Psi)\le\frac14\lambda w(B')+|M|+O(\log(|M|+2))$.

\emph{Step 5 (the tables are random).} On the other hand $\K(f_{[n]}\mid\Psi)\le\K(f_{B'}\mid\Psi)+\lambda w([n]\setminus B')+O((|B'|+1)\log n)$, so $\mathcal G$ gives $\lambda w(B')\le\K(f_{B'}\mid\Psi)+O((|B'|+1)\log n)$ (this is \cite[Eq.~(11)]{Hir22}). (With $\lceil c\log_2n\rceil$ in place of $\lceil\log_2n\rceil$ in the definition of $\mathcal G$, for a constant $c\ge1$, the argument of Section~\ref{sec:red} gives $\Pr[\mathcal G]\ge1-n^{-c}-n^{-3}$, as $2^{n_k}\ge\lambda\ge n^4$.)

\emph{Step 6 (conclusion).} Together, $|M|+O(\log(|M|+2))\ge(\frac34-o(1))\lambda w(B')$ with $|B'|+1\le2w(B')$ for nonempty $B'$. If $B'=\emptyset$, (b) is trivial. If $|M|\le\lambda^2$ the $O(\log(|M|+2))$ term is $o(\lambda)\le o(\lambda w(B'))$; if $|M|>\lambda^2$ then $|M|>\lambda^{5/4}\ge\lambda w([n])\ge\lambda w(B')$. In both cases (b) holds. \qed

\section{The depth-five circuit}\label{app:yes}

This appendix states and proves the lookup lemma and the merged-table lemma, and then proves Lemma~\ref{lem:yes}.

\begin{lemma}[{lookup; dual form of \cite[Theorem~1]{JS}}]\label{lem:lookup}
Let $L\ge2$, $F\colon\{0,1\}^L\to\{0,1\}$, index the positions of an address by $\{0,\dots,L-1\}$, and split them into $P_1$ with $|P_1|=\lceil L/2\rceil$ and $P_2$ with $|P_2|=\lfloor L/2\rfloor$. For an address $A\in\{0,1\}^L$ let
\[\Dec_{a}:=\bigwedge_{\iota\in P_1}[A_\iota=a_\iota]\quad(a\in\{0,1\}^{P_1}),\]
\[O^{\pm}_{\beta}:=\bigvee\Big(\{[A_\iota\ne\beta_\iota]:\iota\in P_2\}\cup\{\Dec_a:F(a,\beta)=\tfrac{1\pm1}2\}\Big)\quad(\beta\in\{0,1\}^{P_2}).\]
Then $\bigwedge_\beta O^+_\beta=F(A)$ and $\bigwedge_\beta O^-_\beta=\neg F(A)$ for every $A$. There are $2^{\lceil L/2\rceil}+2\cdot2^{\lfloor L/2\rfloor}\le3\cdot2^{L/2}$ gates $\Dec_a,O^\pm_\beta$. With literal address bits, $F$ alone has an $\ACz$ circuit of depth $3$ with $2^{\lceil L/2\rceil}+2^{\lfloor L/2\rfloor}+1$ gates.
\end{lemma}

\begin{proof}
Exactly one $\Dec_a$ fires, the one with $a=A|_{P_1}$. For $\beta=A|_{P_2}$ no mismatch input of $O^+_\beta$ is true, so $O^+_\beta=F(A)$; for $\beta\ne A|_{P_2}$ some mismatch input is true and $O^+_\beta=1$. The same holds for $O^-$ with $\neg F$. For even $L$ the count is $3\cdot2^{L/2}$; for odd $L$ it is $2^{(L+1)/2}+2\cdot2^{(L-1)/2}=2\sqrt2\cdot2^{L/2}$. Each $O_\beta$ has fan-in at least $|P_2|\ge1$, so it is a gate.
\end{proof}

\begin{lemma}[merged table]\label{lem:merge}
Let $T\subseteq[n]$ be nonempty with $w(T)\le\theta$. List $T$ by $n_k$ decreasing (ties by index), let $\mathrm{off}_k$ be the sum of $2^{n_{k'}}$ over the $k'$ before $k$, $\Sigma_T:=\sum_{k\in T}2^{n_k}$, $L:=\lceil\log_2(\Sigma_T+1)\rceil$ (as every address is below $\Sigma_T$, $\lceil\log_2\Sigma_T\rceil$ bits would also do), and $F\colon\{0,1\}^L\to\{0,1\}$ with $F(\mathrm{off}_k+a)=f_k(a)$ for $k\in T$, $a\in\{0,1\}^{n_k}$, and $F=0$ elsewhere. Then $\mathrm{off}_k+a=\mathrm{off}_k\vee a$ bitwise, $2^{L/2}<2\sqrt{\theta\lambda}$, and $L\ge3$.
\end{lemma}

\begin{proof}
Every earlier block has size a power of two at least $2^{n_k}$, so $2^{n_k}$ divides $\mathrm{off}_k$ and the low $n_k$ bits of $\mathrm{off}_k$ are $0$. Since $2^{n_k}<2w(k)\lambda$, $\Sigma_T<2\theta\lambda$, so $\Sigma_T+1\le2\theta\lambda$ (integers) and $2^L<2(\Sigma_T+1)\le4\theta\lambda$. Finally, $T$ is nonempty, so $\Sigma_T\ge2^{n_k}\ge\lambda\ge n^4$ for any $k\in T$, and $L\ge3$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:yes}]
Let $T$ be as in Theorem~\ref{thm:source}(iii); $T\ne\emptyset$ because formulas have terms. For each $j$ let $t_j\subseteq T$ be the first term of $\phi_j$ contained in $T$, with variables $\mathrm{pt}_1(j)<\dots<\mathrm{pt}_D(j)$. Let $F,L,\mathrm{off}$ be as in Lemma~\ref{lem:merge}, and $P_1,P_2$ as in Lemma~\ref{lem:lookup}. For a slot $(u,i)\in[D]\times\{0,\dots,K-1\}$, an address position $\iota<L$ and $j_0\in[\nu]$, let $k=\mathrm{pt}_u(j_0)$, $p=p_{j_0}(t_{j_0},k)$, $y=z_{S_{(k,p)}}$, and let $h^{u,i,\iota}_{j_0}(x)$ be bit $\iota$ of $a_i(y)$ (walk with $G_k$) if $\iota<n_k$, and the constant bit $\iota$ of $\mathrm{off}_k$ if $\iota\ge n_k$. It depends on at most $1+(K-1)d_{\max}$ bits of $z$ ($d_{\max}=\max_kd_k$). For $j\in[\nu]$, the address of slot $(u,i)$ is $A_{u,i}(x):=(h^{u,i,\iota}_{j}(x))_{\iota<L}=\mathrm{off}_k\vee a_i(z_{S_{(k,p)}})$ with $k=\mathrm{pt}_u(j)$, and $F(A_{u,i})=f_k(a_i(z_{S_{(k,p)}}))$ by Lemma~\ref{lem:merge}. Write $\mathrm{lits}(j_0)$ for the $J$ literals of ``$j=j_0$'', so $\bigvee\neg\mathrm{lits}(j_0)=[j\ne j_0]$.

In words: for each $u\in[D]$ (the $u$-th variable of the term $t_j$) and each walk step $i<K$, a \emph{slot} $(u,i)$, the circuit computes the address in the merged table $F$ of the value the walk code needs and looks it up (levels 1 to 3, with the last AND of the lookup merged into level 4); it then outputs the parity of the $DK$ looked-up bits and the $D$ masked share bits, which is $b$ on the support of $E$ (levels 4 and 5, an OR over the odd patterns of an AND that tests a pattern). Because $j$ is part of the input, the circuit does not know in advance which variable $\mathrm{pt}_u(j)$ it must read. Level 1 therefore contains, for every possible value $j_0$ of $j$, the clauses of a CNF for each polarity of each address bit of the variable $\mathrm{pt}_u(j_0)$, each clause switched off (made constantly $1$) by the guard $[j\ne j_0]$ when $j\ne j_0$; the AND of all these guarded clauses, folded into the level-2 decoder and mismatch tests, equals $[A_{u,i,\iota}=e]$ (address bit $\iota$ of slot $(u,i)$ has the value $e$) for the true $j$. These guarded clauses cost at most $2DKL\nu2^{1+(K-1)d_{\max}}$ gates, which the count at the end of the proof shows is $o(\sqrt{\theta\lambda})$.

The circuit has five levels, summarized here and defined below ($\mx:=D(K+1)$):

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{1.4cm}>{\raggedright\arraybackslash}p{4.4cm}>{\raggedright\arraybackslash}p{4.4cm}>{\raggedright\arraybackslash}p{4.8cm}@{}}
level & gates & value on $x=(j,z,\xi)$, $j\in[\nu]$ & number\\
\hline
1 (OR) & address clauses $C^e_{u,i,\iota}$, share clauses $X^\pm_u$ & clauses guarded by $[j\ne j_0]$ & $\le2DKL\nu2^{1+(K-1)d_{\max}}+2D\nu$\\
2 (AND) & $\Dec_{u,i,a}$, mismatch gates $[A_{u,i,\iota}=e]$ & $[A_{u,i}|_{P_1}=a]$, $[A_{u,i,\iota}=e]$ & $\le DK2^{\lceil L/2\rceil}+2DKL$\\
3 (OR) & $O^\pm_{u,i,\beta}$ & as in Lemma~\ref{lem:lookup} & $2DK2^{\lfloor L/2\rfloor}$\\
4 (AND) & $R_\sigma$, $\sigma\in\{0,1\}^{\mx}$ odd & all $\mx$ bits of the parity equal $\sigma$ & $2^{\mx-1}$\\
5 (OR) & output & parity of the $\mx$ bits, $=b$ on the support of $E$ & $1$
\end{tabular}
\end{center}

\emph{Level 1 (OR).} For $e\in\{0,1\}$ write $[h^{u,i,\iota}_{j_0}=e]$ as a CNF over its at most $1+(K-1)d_{\max}$ variables (at most $2^{1+(K-1)d_{\max}}$ clauses; none if it is constant $1$, the empty clause if it is constant $0$), and for each clause $c$ make the gate $\bigvee(\neg\mathrm{lits}(j_0)\cup c)$. Let $C^e_{u,i,\iota}$ be the set of these gates over all $j_0$; for $j\in[\nu]$, $\bigwedge C^e_{u,i,\iota}=\bigwedge_{j_0}([j\ne j_0]\vee[h^{u,i,\iota}_{j_0}=e])=[A_{u,i,\iota}=e]$. Also, for each $u$, the gates $\bigvee(\neg\mathrm{lits}(j_0)\cup\{\xi_{\pi_{j_0}(t_{j_0},\mathrm{pt}_u(j_0))}\})$ form a set $X^+_u$ and the same with $\neg\xi$ a set $X^-_u$; for $j\in[\nu]$, $\bigwedge X^+_u=\xi_{\pi_j(t_j,\mathrm{pt}_u(j))}=:\zeta_u$ and $\bigwedge X^-_u=\neg\zeta_u$.

\emph{Level 2 (AND).} For each slot and $a\in\{0,1\}^{P_1}$, one gate $\Dec_{u,i,a}:=\bigwedge\bigcup_{\iota\in P_1}C^{a_\iota}_{u,i,\iota}$, and for $\iota\in P_2$, $e\in\{0,1\}$, the gate $\bigwedge C^e_{u,i,\iota}=[A_{u,i,\iota}=e]$.

\emph{Level 3 (OR).} The gates $O^\pm_{u,i,\beta}$ of Lemma~\ref{lem:lookup} for the address $A_{u,i}$, with $[A_\iota\ne\beta_\iota]$ the level-2 gate $[A_{u,i,\iota}=1-\beta_\iota]$.

\emph{Level 4 (AND).} For each $\sigma\in\{0,1\}^{\mx}$ of odd weight, with one coordinate $\sigma_{u,i}$ for each slot $(u,i)$ and one coordinate $\sigma_u$ for each $u\in[D]$ ($\mx=DK+D$ coordinates in all): $R_\sigma:=\bigwedge\big(\bigcup_{(u,i)}\{O^{\sigma_{u,i}}_{u,i,\beta}:\beta\}\cup\bigcup_uX^{\sigma_u}_u\big)$, where $O^1=O^+$, $O^0=O^-$, $X^1=X^+$, $X^0=X^-$. By Lemma~\ref{lem:lookup}, $R_\sigma=1$ iff $F(A_{u,i})=\sigma_{u,i}$ for every slot and $\zeta_u=\sigma_u$ for every $u$.

\emph{Level 5 (OR).} $\mathrm{out}:=\bigvee_\sigma R_\sigma$, the parity of the $\mx$ bits $F(A_{u,i})$, $\zeta_u$.

A gate whose input set is empty computes a constant ($1$ for AND, $0$ for OR); we replace it by that constant, which is free, so the count below is an upper bound and every remaining gate has an input. Every OR is at level 1, 3 or 5 and every AND at level 2 or 4, so the depth is at most $5$. \emph{Correctness.} Let $x=(j,z,\xi)$ be in the support of $E$ with label $b$; then $j\in[\nu]$. For $k=\mathrm{pt}_u(j)$ and $p=p_j(t_j,k)$, $\bigoplus_{i<K}F(A_{u,i})\oplus\zeta_u=\hat f_k(z_{S_{(k,p)}})\oplus\xi_{\pi_j(t_j,k)}=r_{t_j,k}$, so $\mathrm{out}=\bigoplus_{k\in t_j}r_{t_j,k}=b$.

\emph{Count.} Lookup gates: at most $3DK\cdot2^{L/2}<6DK\sqrt{\theta\lambda}$ (Lemmas~\ref{lem:lookup},~\ref{lem:merge}). Mismatch gates at most $2DKL$ (in fact $2DK\lfloor L/2\rfloor\le DKL$); address clauses at most $2DKL\nu\,2^{1+(K-1)d_{\max}}$; share clauses at most $2D\nu$; level 4 and 5 at most $2^{\mx-1}+1$. Since $K=O(\log\log n)$, $d_{\max}=O(\log\log n)$ and $L=O(\log n)$, we have $2^{1+(K-1)d_{\max}}=n^{o(1)}$ and $2^{\mx}=(\log n)^{O(1)}$; with $\nu\le\sqrt\lambda/n\le\sqrt{\theta\lambda}/n$ all gates other than the lookups number at most $\sqrt{\theta\lambda}\,n^{-1+o(1)}+(\log n)^{O(1)}=o(\sqrt{\theta\lambda})$, a bound that depends only on $n$. So the circuit has at most $7DK\sqrt{\theta\lambda}\le s$ gates for all large $n_0$ (any constant above $6$ in place of $7$ would do).
\end{proof}

\section{Yes circuits counted in wires}\label{app:wires}

\emph{Overview.} The circuits follow the gate-counted circuit of Lemma~\ref{lem:yes}: for each variable of the chosen term and each walk step, find the needed table value and output the parity of these values and of the masked shares. Two things change. A lookup in a table of $2^m$ entries uses Lupanov's strips (below) and costs $O(2^m/m)$ wires; the address of the value is computed and decoded, one half of the address at a time, by DNFs (Lemma~\ref{lem:dec}). The parity is then computed by threshold gates written as majority gates, in depth $5$ (Lemma~\ref{lem:majw}), or by a CNF of AND and OR gates, in depth $6$ (Lemma~\ref{lem:acw}).

\begin{lemma}\label{lem:yeswires}
If $\varphi$ is satisfiable, then for every choice of the tables $f_k$ and the families $G_k$, and for all $n_0$ above a bound that does not depend on these choices, a MAJ circuit of depth at most $5$ with at most $(16K+1)\,\theta\lambda/\log_2\lambda$ wires and an $\ACz$ circuit of depth at most $6$ with at most $(8DK+1)\,\theta\lambda/\log_2\lambda$ wires agree with $f_E$. In both circuits every gate reads each literal and each gate at most once, and both have at most $\sw$ wires.
\end{lemma}

The two circuits are built in Lemmas~\ref{lem:majw} and~\ref{lem:acw} below; the last claim holds because $D\ge1$ (the majority circuit does not need the factor $D$ in $\sw$; one threshold serves both circuits, and the gap absorbs the factor). Throughout this appendix, $\varphi$ is satisfiable, $T$ is as in Theorem~\ref{thm:source}(iii), and for each $j\in[\nu]$, $t_j$ is the first term of $\phi_j$ contained in $T$, with variables $\mathrm{pt}_1(j)<\dots<\mathrm{pt}_D(j)$, as in the proof of Lemma~\ref{lem:yes}. For a string $u$ of input bits and a constant string $e$ of the same length, $\lits[u=e]$ is the set of $|u|$ literals that are all true exactly when $u=e$; $\lits(j_0):=\lits[j=j_0]$ ($J$ literals), as before. For $k\in T$ let $\cJ_k:=\{j_0\in[\nu]:k\in t_{j_0}\}$, and for $j_0\in\cJ_k$ let $p(j_0,k):=p_{j_0}(t_{j_0},k)$ and $\pi(j_0,k):=\pi_{j_0}(t_{j_0},k)$. By the definition of $E$, for every sample $x=(j,z,\xi)$ with label $b$,
\begin{equation}\label{eq:share}
\xi_{\pi(j,k)}=r_{t_j,k}\oplus\hat f_k\big(z_{S_{(k,p(j,k))}}\big)\quad(k\in t_j),\qquad\bigoplus_{k\in t_j}r_{t_j,k}=b.
\end{equation}
Since each $t_j$ has $D$ variables, $\sum_{k\in T}|\cJ_k|=D\nu$. Variables $k\in T$ with $\cJ_k=\emptyset$ play no role, and below $k$ ranges over the $k\in T$ with $\cJ_k\ne\emptyset$. The $o(1)$ terms below tend to $0$ as $n_0\to\infty$ at a rate that depends only on $n$, and `large $n_0$' is meant in the same uniform sense.

\paragraph{Strips.} Fix $k$ and write $m:=n_k$, $m_1:=\lfloor m/2\rfloor$, $m_2:=\lceil m/2\rceil$; an address $a\in\{0,1\}^m$ is written $a=(a',a'')$ with $a'$ its first $m_1$ and $a''$ its last $m_2$ coordinates. Let $\wdt\ge2$ be an integer (the width) and split $\{0,1\}^{m_2}$ into $\lceil2^{m_2}/\wdt\rceil$ sets of at most $\wdt$ elements each, the \emph{strips}. Let $g\colon\{0,1\}^m\to\{0,1\}$. The \emph{pattern} of $a'$ on a strip $R$ is the vector $(g(a',a''))_{a''\in R}$. Let $\Omega^g$ be the set of pairs $(R,\omega)$ of a strip $R$ and a nonzero vector $\omega\in\{0,1\}^R$ that is the pattern on $R$ of at least one $a'$, and for $(R,\omega)\in\Omega^g$ put
\[P^g_{R,\omega}:=\{a':\text{the pattern of $a'$ on $R$ is }\omega\},\qquad Q_{R,\omega}:=\{a''\in R:\omega_{a''}=1\}.\]
This is Lupanov's division of a table into strips \cite[Section~1.4.1]{Juk12}. We use two facts.
\begin{enumerate}[(S1)]
\item For every address $(a',a'')$, the number of $(R,\omega)\in\Omega^g$ with $a'\in P^g_{R,\omega}$ and $a''\in Q_{R,\omega}$ is $g(a',a'')$. Indeed, only the strip $R$ that contains $a''$ and the pattern $\omega$ of $a'$ on $R$ can qualify, and they do exactly if $\omega_{a''}=g(a',a'')=1$ (then $\omega$ is nonzero and occurs).
\item $\sum_{(R,\omega)\in\Omega^g}|P^g_{R,\omega}|\le\lceil2^{m_2}/\wdt\rceil2^{m_1}\le2^m/\wdt+2^{m_1}$, because for a fixed strip the sets $P^g_{R,\omega}$ are disjoint; $|\Omega^g|\le\lceil2^{m_2}/\wdt\rceil2^{\wdt}\le2^{m_2+\wdt}$ (as $\wdt\ge2$ and $m_2\ge1$); and $\sum_{(R,\omega)\in\Omega^g}|Q_{R,\omega}|\le\wdt\,2^{m_2+\wdt}$.
\end{enumerate}

\begin{lemma}[address decoders]\label{lem:dec}
Let $k\in T$, $0\le i\le K-1$ and $\emptyset\ne\mathcal I\subseteq\cJ_k$, and let $m,m_1,m_2$ be as above. For $j_0\in\cJ_k$ the string $z_{S_{(k,p(j_0,k))}}$ consists of fixed coordinates of $z$; let $v^{j_0}\in\{0,1\}^m$ be its first $m$ coordinates and $c^{j_0}_1,\dots,c^{j_0}_{K-1}\in\{0,1\}^{d_k}$ the following $K-1$ blocks of $d_k$ coordinates, so that $a_i(z_{S_{(k,p(j_0,k))}})=v^{j_0}\oplus o_i(c^{j_0}_1,\dots,c^{j_0}_i)$, where $o_i(\bar c):=g_{\bar c_1}\oplus\dots\oplus g_{\bar c_i}$ for $\bar c=(\bar c_1,\dots,\bar c_i)\in(\{0,1\}^{d_k})^i$ and $(g_c)=G_k$ ($o_0:=0$). For $a'\in\{0,1\}^{m_1}$ and $a''\in\{0,1\}^{m_2}$ let
\begin{align*}
\Row^{\mathcal I,i}_{a'}&:=\bigvee_{j_0\in\mathcal I}\ \bigvee_{\bar c\in(\{0,1\}^{d_k})^i}\ \bigwedge\Big(\lits(j_0)\cup\lits\big[(c^{j_0}_1,\dots,c^{j_0}_i)=\bar c\big]\cup\lits\big[(v^{j_0})'=a'\oplus o_i(\bar c)'\big]\Big),\\
\Col^{\mathcal I,i}_{a''}&:=\bigvee_{j_0\in\mathcal I}\ \bigvee_{\bar c\in(\{0,1\}^{d_k})^i}\ \bigwedge\Big(\lits(j_0)\cup\lits\big[(c^{j_0}_1,\dots,c^{j_0}_i)=\bar c\big]\cup\lits\big[(v^{j_0})''=a''\oplus o_i(\bar c)''\big]\Big).
\end{align*}
Then for every input $x=(j,z,\xi)$:
\begin{enumerate}[(a)]
\item if $j\notin\mathcal I$, every $\Row^{\mathcal I,i}_{a'}$ and every $\Col^{\mathcal I,i}_{a''}$ is $0$;
\item if $j\in\mathcal I$ and $y:=z_{S_{(k,p(j,k))}}$, then $\Row^{\mathcal I,i}_{a'}(x)=[a'=a_i(y)']$ and $\Col^{\mathcal I,i}_{a''}(x)=[a''=a_i(y)'']$;
\item these gates are $(2^{m_1}+2^{m_2})|\mathcal I|2^{id_k}$ ANDs, each with at most $J+id_k+m_2$ inputs, all of them distinct literals, and $2^{m_1}+2^{m_2}$ ORs, each reading $|\mathcal I|2^{id_k}$ of the ANDs; they have at most $3\cdot2^{m/2}|\mathcal I|2^{id_k}(J+id_k+m_2+1)$ wires in all.
\end{enumerate}
\end{lemma}

\begin{proof}
The AND with index $(j_0,\bar c)$ is true only if $j=j_0$ and $(c^{j_0}_1,\dots,c^{j_0}_i)=\bar c$. This gives (a). For $j\in\mathcal I$, only the ANDs with $j_0=j$ and $\bar c=(c^{j}_1,\dots,c^{j}_i)$ can be true, and that AND of $\Row^{\mathcal I,i}_{a'}$ is true exactly if $(v^{j})'=a'\oplus o_i(\bar c)'$, that is, $a'=(v^j\oplus o_i(\bar c))'=a_i(y)'$; the same holds for $\Col$ with the last $m_2$ coordinates. This gives (b). In (c), the three sets of literals of an AND concern different input coordinates, and $2^{m_1}+2^{m_2}\le3\cdot2^{m/2}$.
\end{proof}

In the two circuits below, the decoders of one $k$ and one $i$ are used with sets $\mathcal I$ that are disjoint subsets of $\cJ_k$, so by (c) they have at most $3\cdot2^{m/2}|\cJ_k|2^{Kd_{\max}}(J+Kd_{\max}+m)$ wires in all ($d_{\max}=\max_kd_k$). Since $|\cJ_k|\le\nu\le\sqrt\lambda/n\le2^{m/2}/n$, $Kd_{\max}=O((\log\log n)^2)$ and $J+m=O(\log n)$, this is
\begin{equation}\label{eq:deccost}
\text{at most }2^m\,n^{-1+o(1)}\text{ wires for the decoders of one $k$ and one $i$.}
\end{equation}

\begin{lemma}[majority circuit]\label{lem:majw}
For all large $n_0$ there is a MAJ circuit of depth at most $5$ with at most $(16K+1)\,\theta\lambda/\log_2\lambda$ wires that agrees with $f_E$ and in which every gate reads each literal and each gate at most once.
\end{lemma}

\begin{proof}
For each $k$ use strips of width $\wdt:=m_1-\lceil3\log_2m\rceil$ ($m=n_k$; $\wdt\ge2$ for large $n_0$, as $m\ge\log_2\lambda\ge4\log_2n$), and write $\Omega_k:=\Omega^{f_k}$, $P_{R,\omega}:=P^{f_k}_{R,\omega}$. We first build a circuit $\mathcal T$ of unweighted threshold gates $[y_1+\dots+y_F\ge t]$, $1\le t\le F$; AND is the case $t=F$ and OR the case $t=1$.
\begin{itemize}[label=$\bullet$]
\item \emph{Level 1 (AND).} For each $k$ and each $i<K$, the ANDs of the gates $\Row^{\cJ_k,i}_{a'}$ and $\Col^{\cJ_k,i}_{a''}$ of Lemma~\ref{lem:dec}; and for each $k$ and each $j_0\in\cJ_k$ the share gate $\mathrm{Sh}_{k,j_0}:=\bigwedge\big(\lits(j_0)\cup\{\xi_{\pi(j_0,k)}\}\big)$.
\item \emph{Level 2 (OR).} The gates $\Row^{k,i}_{a'}:=\Row^{\cJ_k,i}_{a'}$ and $\Col^{k,i}_{a''}:=\Col^{\cJ_k,i}_{a''}$.
\item \emph{Level 3 (threshold $2$).} For each $k$, each $i<K$ and each $(R,\omega)\in\Omega_k$,
\[H^{k,i}_{R,\omega}:=\Big[\sum_{a'\in P_{R,\omega}}\Row^{k,i}_{a'}+\sum_{a''\in Q_{R,\omega}}\Col^{k,i}_{a''}\ge2\Big].\]
\item \emph{Level 4.} For $t=1,\dots,\mx$ (recall $\mx=D(K+1)$) the gate $T_t:=[S\ge t]$, where $S$ is the sum of all gates $H^{k,i}_{R,\omega}$ and all gates $\mathrm{Sh}_{k,j_0}$. If $t$ exceeds the number of these gates, $T_t$ is the constant $0$.
\item \emph{Level 5.} $\mathrm{out}:=\big[\sum_{t\text{ odd}}T_t+\sum_{t\text{ even}}(1-T_t)\ge1+\lfloor\mx/2\rfloor\big]$, the sums over $t\in[\mx]$. The negated inputs $1-T_t$ are supplied below.
\end{itemize}

\emph{Correctness.} Let $x=(j,z,\xi)$ be in the support of $E$ with label $b$. For $k\notin t_j$ we have $j\notin\cJ_k$, so by Lemma~\ref{lem:dec}(a) all $\Row^{k,i}$ and $\Col^{k,i}$ are $0$, hence all $H^{k,i}_{R,\omega}$ are $0$; and $\mathrm{Sh}_{k,j_0}=0$ for all $j_0\in\cJ_k$, as $j_0\ne j$. For $k\in t_j$ let $y_k:=z_{S_{(k,p(j,k))}}$. By Lemma~\ref{lem:dec}(b), among the gates $\Row^{k,i}$ exactly $\Row^{k,i}_{a_i(y_k)'}$ is $1$, and among the $\Col^{k,i}$ exactly $\Col^{k,i}_{a_i(y_k)''}$; so $H^{k,i}_{R,\omega}=1$ exactly if $a_i(y_k)'\in P_{R,\omega}$ and $a_i(y_k)''\in Q_{R,\omega}$, and by (S1) $\sum_{(R,\omega)\in\Omega_k}H^{k,i}_{R,\omega}=f_k(a_i(y_k))$. Also $\sum_{j_0\in\cJ_k}\mathrm{Sh}_{k,j_0}=\xi_{\pi(j,k)}$. Hence
\[S=\sum_{k\in t_j}\Big(\sum_{i<K}f_k(a_i(y_k))+\xi_{\pi(j,k)}\Big)\in\{0,\dots,\mx\},\qquad S\equiv\bigoplus_{k\in t_j}\big(\hat f_k(y_k)\oplus\xi_{\pi(j,k)}\big)=b\pmod 2\]
by~\eqref{eq:share}. As $T_t=[S\ge t]$ and $S\le\mx$, $\sum_{t\text{ odd}}T_t-\sum_{t\text{ even}}T_t=\sum_{t=1}^{S}(-1)^{t+1}=[S\text{ odd}]$, so the sum read by the output gate is $[S\text{ odd}]+\lfloor\mx/2\rfloor$ and $\mathrm{out}=[S\text{ odd}]=b$.

\emph{Wires of levels 1 to 4.} Fix $k$ and $i$, $m=n_k$. The decoders cost at most $2^mn^{-1+o(1)}$ wires by~\eqref{eq:deccost}. By (S2) the gates $H^{k,i}_{R,\omega}$ number at most $2^{m_2+\wdt}\le2^m/m^3$ and have at most $2^m/\wdt+2^{m_1}+\wdt\,2^{m_2+\wdt}$ inputs; since $\wdt\ge m/2-3\log_2m-\frac32$ and $\wdt\le m$, this is at most $(2+O(\log m/m))\,2^m/m$. The share gates of $k$ have $|\cJ_k|(J+1)$ inputs. Each of the $\mx$ gates of level 4 reads every $H$ gate and every share gate, at most $\mx\big(\sum_kK2^{n_k}/n_k^3+D\nu\big)$ wires. Now $\log_2\lambda\le n_k=O(\log n)$, $K=O(\log\log n)$, $\mx=O(\log\log n)$, $2^{n_k}<2w(k)\lambda$, $\sum_{k\in T}w(k)\le\theta$ and $D\nu(J+1+\mx)\le\sqrt\lambda\cdot O(\log n)/n$. So the number $W_0$ of wires of levels 1 to 4 satisfies
\[W_0\le\sum_k\big(2K+o(1)\big)\frac{2^{n_k}}{n_k}+o\Big(\frac{\theta\lambda}{\log\lambda}\Big)\le\big(4K+o(1)\big)\frac{\theta\lambda}{\log_2\lambda},\]
because the error terms $K\cdot O(\log m/m)$, $Kn^{-1+o(1)}m$ and $\mx K/m^2$ all tend to $0$.

\emph{Majority gates.} A gate $[y_1+\dots+y_F\ge t]$ with $1\le t\le F$ equals the majority of $y_1,\dots,y_F$ and $|F+1-2t|$ constants, ones if $2t<F+1$ and zeros if $2t>F+1$: with $F+1-2t\ge0$ ones the majority of the $2F+1-2t$ inputs is $1$ exactly if $\sum y+F+1-2t\ge F+1-t$, and with $2t-F-1$ zeros the majority of the $2t-1$ inputs is $1$ exactly if $\sum y\ge t$. The number of inputs is odd and at most $2F-1$. Replacing every gate of levels 1 to 4 of $\mathcal T$ in this way gives a circuit $\mathcal T_1$ of majority gates with at most $2W_0$ wires. Next give every gate $g$ of $\mathcal T_1$ a twin $\bar g$: the majority of the twins of the gates that $g$ reads, the negations of the literals that $g$ reads, and the complements of the constants that $g$ reads. A majority of an odd number of inputs satisfies $\mathrm{MAJ}(1-y_1,\dots,1-y_F)=1-\mathrm{MAJ}(y_1,\dots,y_F)$, so by induction on the level $\bar g=1-g$. The twins have at most $2W_0$ wires and sit at the levels of their gates. The output gate reads $T_t$ for odd $t$ and $\bar T_t$ for even $t$ (a constant $T_t=0$ has $\bar T_t=1$) and is converted to a majority gate with at most $2\mx-1$ inputs. The resulting MAJ circuit has at most $4W_0+2\mx\le(16K+o(1))\,\theta\lambda/\log_2\lambda$ wires, which is at most $(16K+1)\,\theta\lambda/\log_2\lambda$ for large $n_0$.

\emph{Depth and reading.} Every wire leads from a literal, a constant or a gate to a gate of a higher level, and there are five levels, so the depth is at most $5$. The gates read by one gate are distinct by construction, and the literals of a level-1 gate are distinct by Lemma~\ref{lem:dec}(c).
\end{proof}

\begin{lemma}[AND/OR circuit]\label{lem:acw}
For all large $n_0$ there is an $\ACz$ circuit of depth at most $6$ with at most $(8DK+1)\,\theta\lambda/\log_2\lambda$ wires that agrees with $f_E$ and in which every gate reads each literal and each gate at most once.
\end{lemma}

\begin{proof}
For $u\in[D]$ and $k\in T$ let $\cJ_{u,k}:=\{j_0\in[\nu]:\mathrm{pt}_u(j_0)=k\}$; for fixed $k$ these are disjoint subsets of $\cJ_k$ with union $\cJ_k$. Call $(u,k,i)$ \emph{active} if $\cJ_{u,k}\ne\emptyset$ and $i<K$. Let $\Pi:=([D]\times\{0,\dots,K-1\})\cup[D]$, a set of $\mx$ positions. For each $k$ use strips of width $\wdt':=m_1-\lceil3\log_2m\rceil-\mx-\lceil\log_2(DK)\rceil$ ($m=n_k$; $\wdt'\ge2$ for large $n_0$, as $\mx+\log_2(DK)=O(\log\log n)$), and let $\Omega^+_k:=\Omega^{f_k}$, $P^+_{R,\omega}:=P^{f_k}_{R,\omega}$ and $\Omega^-_k:=\Omega^{1-f_k}$, $P^-_{R,\omega}:=P^{1-f_k}_{R,\omega}$.
\begin{itemize}[label=$\bullet$]
\item \emph{Level 1 (AND).} For each active $(u,k,i)$, the ANDs of the gates $\Row^{\cJ_{u,k},i}_{a'}$ and $\Col^{\cJ_{u,k},i}_{a''}$; and for each $u\in[D]$, $j_0\in[\nu]$ and $e\in\{0,1\}$ the gate $\bigwedge\big(\lits(j_0)\cup\lits[\xi_{\pi(j_0,\mathrm{pt}_u(j_0))}=e]\big)$.
\item \emph{Level 2 (OR).} The gates $\Row^{u,k,i}_{a'}:=\Row^{\cJ_{u,k},i}_{a'}$ and $\Col^{u,k,i}_{a''}:=\Col^{\cJ_{u,k},i}_{a''}$; and for each $u$ and $e$ the gate $X^e_u$, the OR over $j_0\in[\nu]$ of the level-1 gates for $(u,j_0,e)$.
\item \emph{Level 3 (OR).} For each active $(u,k,i)$, each sign $\pm$ and each $(R,\omega)\in\Omega^\pm_k$: $U^{u,k,i,\pm}_{R,\omega}:=\bigvee_{a'\in P^\pm_{R,\omega}}\Row^{u,k,i}_{a'}$ and $V^{u,k,i,\pm}_{R,\omega}:=\bigvee_{a''\in Q_{R,\omega}}\Col^{u,k,i}_{a''}$.
\item \emph{Level 4 (AND).} $H^{u,k,i,\pm}_{R,\omega}:=U^{u,k,i,\pm}_{R,\omega}\wedge V^{u,k,i,\pm}_{R,\omega}$.
\item \emph{Level 5 (OR).} For each $e\in\{0,1\}^\Pi$ of even weight, the clause $\mathrm{Cl}_e$: the OR of, for each $(u,i)\in\Pi$, all gates $H^{u,k,i,+}_{R,\omega}$ if $e_{u,i}=0$ and all gates $H^{u,k,i,-}_{R,\omega}$ if $e_{u,i}=1$ (over all $k$ with $(u,k,i)$ active and all $(R,\omega)$), and of, for each $u\in[D]$, the gate $X^1_u$ if $e_u=0$ and $X^0_u$ if $e_u=1$.
\item \emph{Level 6 (AND).} $\mathrm{out}:=\bigwedge_e\mathrm{Cl}_e$.
\end{itemize}

\emph{Correctness.} Let $x=(j,z,\xi)$ be in the support of $E$ with label $b$. For $u\in[D]$ let $k:=\mathrm{pt}_u(j)$, $y_u:=z_{S_{(k,p(j,k))}}$, $\zeta_{u,i}:=f_k(a_i(y_u))$ for $i<K$, and $\zeta_u:=\xi_{\pi(j,k)}$; this defines $\zeta\in\{0,1\}^\Pi$. For $k'\ne k$ we have $j\notin\cJ_{u,k'}$, so by Lemma~\ref{lem:dec}(a) the decoders of $(u,k',i)$ are $0$ and so are the gates $U,V,H$ above them. For $k$, Lemma~\ref{lem:dec}(b) gives $U^{u,k,i,\pm}_{R,\omega}=[a_i(y_u)'\in P^\pm_{R,\omega}]$ and $V^{u,k,i,\pm}_{R,\omega}=[a_i(y_u)''\in Q_{R,\omega}]$, so by (S1) for $f_k$ and for $1-f_k$, the OR of the gates $H^{u,k,i,+}_{R,\omega}$ is $\zeta_{u,i}$ and the OR of the gates $H^{u,k,i,-}_{R,\omega}$ is $1-\zeta_{u,i}$. Also $X^e_u=[\zeta_u=e]$. Hence $\mathrm{Cl}_e=\bigvee_{\varpi\in\Pi}[\zeta_\varpi\ne e_\varpi]=[\zeta\ne e]$, and $\mathrm{out}=1$ exactly if $\zeta$ differs from every vector of even weight, that is,
\[\mathrm{out}=\bigoplus_{\varpi\in\Pi}\zeta_\varpi=\bigoplus_{u\in[D]}\Big(\bigoplus_{i<K}f_{\mathrm{pt}_u(j)}(a_i(y_u))\oplus\zeta_u\Big)=\bigoplus_{k\in t_j}\big(\hat f_k(z_{S_{(k,p(j,k))}})\oplus\xi_{\pi(j,k)}\big)=b\]
by~\eqref{eq:share}.

\emph{Depth and reading.} The gates of level 5 read gates of levels 4 and 2, and all other gates read literals or gates of the level below; so the depth is at most $6$. Every clause contains a gate $X^e_u$, the sets $P^\pm_{R,\omega}$ and $Q_{R,\omega}$ are nonempty, and the gates read by one gate are distinct; so every gate has an input and reads each source once.

\emph{Wires.} Fix $k$, $m=n_k$. For each $i$, the decoders of the active $(u,k,i)$, $u\in[D]$, cost at most $2^mn^{-1+o(1)}$ wires by~\eqref{eq:deccost}. For each active $(u,k,i)$ and each sign, by (S2) with width $\wdt'$: the gates $U$ have at most $2^m/\wdt'+2^{m_1}$ inputs, the gates $V$ at most $\wdt'2^{m_2+\wdt'}$, and there are at most $2^{m_2+\wdt'}\le2^m/(m^32^{\mx}DK)$ gates $H$, with two inputs each. A gate $H^{u,k,i,\pm}_{R,\omega}$ is read by the clauses $\mathrm{Cl}_e$ with a prescribed value of $e_{u,i}$, which are $2^{\mx-2}$ of the $2^{\mx-1}$ clauses (note $\mx\ge2$). Since $\wdt'\ge m/2-3\log_2m-2\mx-\frac52$ (note $\log_2(DK)\le\mx$) and $\wdt'\le m$, one sign of one active $(u,k,i)$ costs at most
\[\Big(2+O\Big(\frac{\log m+\mx}{m}\Big)\Big)\frac{2^m}{m}\]
wires above the decoders, and $k$ has at most $2DK$ such pairs. The gates on $j$ and $\xi$ have at most $2D\nu(J+2)$ wires, the gates $X^e_u$ are read by $2D\cdot2^{\mx-2}$ clause wires, and the output gate has $2^{\mx-1}$ inputs; as $\nu\le\sqrt\lambda/n$ and $2^{\mx}=(\log n)^{O(1)}$, these are $o(\theta\lambda/\log\lambda)$. With $DK(\log m+\mx)/m\to0$, $2^{n_k}<2w(k)\lambda$, $n_k\ge\log_2\lambda$ and $\sum_{k\in T}w(k)\le\theta$, the circuit has at most
\[\sum_k\big(4DK+o(1)\big)\frac{2^{n_k}}{n_k}+o\Big(\frac{\theta\lambda}{\log\lambda}\Big)\le\big(8DK+o(1)\big)\frac{\theta\lambda}{\log_2\lambda}\]
wires, which is at most $(8DK+1)\,\theta\lambda/\log_2\lambda$ for large $n_0$.
\end{proof}

\section{Size in wires: the No side, the agreement bound and the average case}\label{app:ave}

\begin{lemma}\label{lem:wdesc}
Every SYM circuit on $q$ inputs with $W\ge1$ wires whose output is a gate, repeated readings of a source allowed and counted, has a self-delimiting description of at most $W(\Lambda+8)+7$ bits, $\Lambda:=\lceil\log_2(W+2q+3)\rceil$, from which a fixed program, given $q$, evaluates it.
\end{lemma}

\begin{proof}
Delete every gate that is not an ancestor of the output; this removes wires only. Let $\Gamma$ gates remain, in a topological order $g_1,\dots,g_\Gamma$ with the output last, and let $t_i$ be the number of inputs of $g_i$, so $\sum_it_i\le W$. Every gate other than the output is read by some gate, and wires that leave different gates are different, so $\Gamma\le W+1$. Write $\Gamma$ self-delimited ($2\lceil\log_2(\Gamma+1)\rceil+2\le2W+4$ bits, as $\lceil\log_2(W+2)\rceil\le W+1$), and then for each $i$: the number $t_i$ self-delimited ($2\lceil\log_2(t_i+1)\rceil+2\le2t_i+2$ bits); the $t_i$ sources of $g_i$, each as one of the $2q+2+\Gamma$ objects (the $2q$ literals, the two constants, the gates) in $\lceil\log_2(\Gamma+2q+2)\rceil\le\Lambda$ bits, a length the evaluator computes from $\Gamma$ and $q$ (as $\Gamma\le W+1$); and the value table $h_{g_i}$ ($t_i+1$ bits). Gate $g_i$ takes at most $t_i(\Lambda+3)+3$ bits, so the total is at most $2W+4+W(\Lambda+3)+3(W+1)=W(\Lambda+8)+7$.
\end{proof}

\begin{corollary}\label{cor:nowires}
Assume $\mathcal G$ and that $\varphi$ is unsatisfiable. For all sufficiently large $n_0$, every SYM circuit $C$ with at most $\gamma\theta\lambda/(4\log_2\lambda)$ wires, repeated readings allowed and counted, has $\Pr_{(x,b)\sim E}[C(x)=b]\le\frac12+2\Delta^{-\alpha}<1$. In particular, no such circuit agrees with $f_E$.
\end{corollary}

\begin{proof}
Let $X:=\gamma\theta\lambda/2$ and let $C$ have $W\le X/(2\log_2\lambda)$ wires. If the output of $C$ is a literal, a constant or a gate without inputs, $C$ computes a literal or a constant, which a program of $O(\log q)$ bits computes. Otherwise $W\ge1$, and by Lemma~\ref{lem:wdesc} with a fixed evaluator, a program of length at most $W(\Lambda+8)+7+C_2$ computes $C$, for a constant $C_2$. Since $\gamma\le\Delta\le\lambda^{1/4}$ and $\theta\le\lambda^{1/4}$, we have $W\le X\le\lambda^{3/2}/2$, so $W+2q+3\le\lambda^{3/2}$ and $\Lambda\le\frac32\log_2\lambda+1$ for large $n_0$ (recall $q=O(\log n)$ and $\lambda\ge n^4$). The program then has length at most $\frac{X}{2\log_2\lambda}\big(\frac32\log_2\lambda+9\big)+7+C_2=\frac34X+O(X/\log\lambda)$. In both cases the length is at most $X$ for large $n_0$, as $X\ge\lambda/2$, and Lemma~\ref{lem:prog} applies to the program.
\end{proof}

The agreement bound and the average-case form count agreement over the defined entries of $f_E$, while Lemma~\ref{lem:prog} bounds a success probability under $E$. The next lemma shows that $E$ is uniform on the defined entries, so the two measures coincide.

\begin{lemma}\label{lem:unif}
Let $\mathcal X:=f_E^{-1}(\{0,1\})$ be the set of defined entries of $f_E$. For $(x,b)\sim E$, the string $x$ is uniform on $\mathcal X$, and $|\mathcal X|=\nu\,2^{\dN}2^{\Delta-T^*+1}$. Hence $\psi:=|\mathcal X|/N$ satisfies $2^{-T^*}<\psi\le2^{1-T^*}\le\frac12$ and $\psi>1/n_0$.
\end{lemma}

\begin{proof}
Let $x=(j,z,\xi)\in\mathcal X$, with label $b=f_E(x)$. A run of $E$ outputs $x$ exactly if it picks this $j$ (probability $1/\nu$), this $z$ (probability $2^{-\dN}$), this $b$ (probability $\frac12$), for each of the $T^*$ terms $t$ of $\phi_j$ the one vector $(r_{t,v})_{v\in t}$ for which the positions $\pi_j(t,v)$ of $\xi$ come out right (probability $2^{-(D-1)}$ for each term, independently, as the vector is uniform on the $2^{D-1}$ vectors of $\{0,1\}^D$ with XOR $b$ and the masks are fixed by $z$ and the tables), and the given bits at the $\Delta-DT^*$ remaining positions (probability $2^{-(\Delta-DT^*)}$). So
\[\Pr_E[x]=\frac1\nu\cdot2^{-\dN}\cdot\frac12\cdot2^{-T^*(D-1)}\cdot2^{-(\Delta-DT^*)}=\frac{2^{-(\Delta-T^*+1)}}{\nu\,2^{\dN}},\]
the same value for every $x\in\mathcal X$, because all formulas have $T^*$ terms. This gives uniformity and $|\mathcal X|$. As $N=2^{J+\dN+\Delta}$ and $J=\lceil\log_2\nu\rceil$, $\psi=(\nu/2^J)\,2^{1-T^*}$ with $\frac12<\nu/2^J\le1$, and $T^*\ge2$. Finally $T^*\le DT^*\le\Delta$ and $2^\Delta\le n_0$, so $\psi>2^{-\Delta}\ge1/n_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:wires}]
Fix $\alpha'$ and $\alpha''$. For $\varphi$ of length below a bound $n^*(\alpha',\alpha'')$, chosen below, at least the constant of Theorem~\ref{thm:source} and large enough that $\Delta\ge2D$, the reduction decides $\varphi$ by brute force and outputs one of two fixed pairs with $s=0$: the Yes instance of Section~\ref{sec:red} (the table of $x_1$ on one input; the literal $x_1$ is a circuit without wires) or the No instance of Section~\ref{sec:red} (the parity of $2$ bits, $N=4$). A circuit without wires computes a literal or a constant, which agrees with the parity of $2$ bits on exactly $2$ of its $4$ entries, so this pair satisfies (N). The reduction outputs the same two pairs in the two degenerate cases of Section~\ref{sec:red}, where they are correct for the reasons given there. Otherwise it outputs $(f_E,\sw)$, in polynomial time.

(Y) is Lemma~\ref{lem:yeswires}. (N) Assume $\mathcal G$, which has probability at least $1-2/n_0$. Since $\sw\le(16DK+2)\theta\lambda/\log_2\lambda$, $\gamma=\Delta^\alpha$, $K=O(\log\Delta)$ and $\log_2N=q=O(\log n_0)=O(\Delta)$, we have $\sw\cdot(\log_2N)^{\alpha'}\le\gamma\theta\lambda/(4\log_2\lambda)$ for all large $n_0$, because $\alpha'<\alpha$. By Corollary~\ref{cor:nowires}, every SYM circuit $C$ with at most $\sw(\log_2N)^{\alpha'}$ wires has $\Pr_E[C(x)=b]\le\frac12+2\Delta^{-\alpha}<1$, and by Lemma~\ref{lem:unif} this probability is the fraction of the defined entries of $f_E$ on which $C$ agrees with $f_E$. Finally $2\Delta^{-\alpha}\le(\log_2N)^{-\alpha''}$ for all large $n_0$, because $\log_2N=O(\Delta)$ and $\alpha''<\alpha$. The bound $n^*(\alpha',\alpha'')$ is chosen so that all these inequalities and Lemma~\ref{lem:yeswires} hold from it on.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ave}]
Fix $\alpha'$. The reduction follows that of Theorem~\ref{thm:wires} (with any fixed $\alpha''$), except for its output. In place of the fixed Yes pair it outputs (the table of $x_1$ on one input, $0$, $0$), and in place of the fixed No pair (the parity of $2$ bits, $0$, $\frac14$); the second is correct because a circuit without wires errs on exactly half of the inputs of the parity of $2$ bits. In the main case it outputs $(f',\sw,\delta^*)$, where $f'(x):=f_E(x)$ for $x\in\mathcal X$, $f'(x)$ is a fresh uniform bit for each $x\notin\mathcal X$, independent of everything else, and
\[\delta^*:=1-\big\lceil(\tfrac12+\tfrac\psi4)N\big\rceil/N.\]
The number of inputs on which a circuit agrees with $f'$ is an integer, so $\mathrm{err}_{f'}(C)\le\delta^*$ holds exactly if $C$ agrees with $f'$ on at least a $\frac12+\frac\psi4$ fraction of $\{0,1\}^q$. We use Hoeffding's inequality in this form: if $N'$ bits are uniform and independent and $g$ is a fixed string, the fraction of positions on which they agree with $g$ is at least $\frac12+\beta$ with probability at most $e^{-2\beta^2N'}$, and at most $\frac12-\beta$ with the same probability. Here $N':=N-|\mathcal X|\ge N/2$ by Lemma~\ref{lem:unif}, and we take $\beta:=\psi/8$, so $e^{-2\beta^2N'}\le e^{-\psi^2N/64}$.

(Y) Let $C$ be one of the two circuits of Lemma~\ref{lem:yeswires}. It is determined by the tables, the families $G_k$ and the CMMSA instance, so it is independent of the fresh bits. It agrees with $f'$ on all of $\mathcal X$, and, except with probability $e^{-\psi^2N/64}$, on more than a $\frac12-\frac\psi8$ fraction of the complement. Then it agrees with $f'$ on at least a $\psi+(1-\psi)(\frac12-\frac\psi8)\ge\frac12+\frac{3\psi}8$ fraction of $\{0,1\}^q$, so $\mathrm{err}_{f'}(C)\le\delta^*$.

(N) Assume $\mathcal G$ and let $n_0$ be large. As in the proof of Theorem~\ref{thm:wires}, every SYM circuit $C$ with at most $\sw(\log_2N)^{\alpha'}$ wires agrees with $f_E$ on at most a $\frac12+2\Delta^{-\alpha}$ fraction of $\mathcal X$, and by the proof of Corollary~\ref{cor:nowires} the function it computes is computed by a program of length at most $X=\gamma\theta\lambda/2$. So these circuits compute fewer than $2^{X+1}$ functions, a set fixed before the fresh bits are drawn. For each of them the fresh bits agree with it on at least a $\frac12+\frac\psi8$ fraction of the complement of $\mathcal X$ with probability at most $e^{-\psi^2N/64}$. Now $\psi>1/n_0\ge1/n$, $n^2\le\lambda^{1/2}$ and $N\ge2^{\dN}\ge2^{4\ell}\ge\lambda^8$, so $\psi^2N/64\ge\lambda^{7}$, while $X+1\le\lambda^{3/2}$; by a union bound, with probability at least $1-2^{-\lambda}$ no such function reaches the fraction $\frac12+\frac\psi8$ on the complement. Then every such circuit agrees with $f'$ on less than a
\[\psi\big(\tfrac12+2\Delta^{-\alpha}\big)+(1-\psi)\big(\tfrac12+\tfrac\psi8\big)\le\tfrac12+\psi\big(2\Delta^{-\alpha}+\tfrac18\big)<\tfrac12+\tfrac\psi4\]
fraction of $\{0,1\}^q$, as $2\Delta^{-\alpha}<\frac18$ for large $n_0$; so $\mathrm{err}_{f'}(C)>\delta^*$.

The failure probability is at most $2e^{-\psi^2N/64}$ in the Yes case and at most $2/n_0+2^{-\lambda}$ in the No case, both below $3/n_0$. The reduction runs in polynomial time: $N=\mathrm{poly}(n)$, and $\lceil(\frac12+\frac\psi4)N\rceil=\lceil N/2+|\mathcal X|/4\rceil$ is computed from the formula for $|\mathcal X|$ in Lemma~\ref{lem:unif}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:wires}]
A circuit of depth at most $5$ (at most $6$) has depth at most $d$ for $d\ge5$ ($d\ge6$), a MAJ circuit is a circuit of each class listed for $d\ge5$, and an $\ACz$ circuit is a circuit of each class listed for $d\ge6$; so the Yes circuits of Theorems~\ref{thm:wires} and~\ref{thm:ave} lie in $\mathcal C$. AND, OR, MAJ, $\mathrm{MOD}_m$ and unweighted threshold gates are SYM gates, and a gate that also reads constants is a SYM gate on its other inputs, so every circuit of $\mathcal C$ is a SYM circuit of at most the same wire-size, and the No sides apply to it. Part (a) follows from Theorem~\ref{thm:wires} (for the first claim, a table that no circuit of at most $s(\log_2N)^{\alpha'}$ wires agrees with is a No instance of the gap problem), and part (b) from Theorem~\ref{thm:ave}.
\end{proof}

\section{Limit of the description-length method}\label{app:limit}

This appendix proves Proposition~\ref{prop:route}.

\emph{First part.} Assume $\mathcal G$ and let a SYM circuit with $\Gamma$ gates agree with $f_E$; its program $M$ has $\Pr_E[M(x)=b]=1$. Take $B'$ from Lemma~\ref{lem:extract}: (a) gives $\Pr_j[\phi_j(\chi_{B'})=1]\ge1-2\eps_x$, so $B'\neq\emptyset$ (this fraction is positive, and every term has $D\ge1$ variables, so no $\phi_j$ is satisfied by $\chi_\emptyset$) and $w(B')\ge w_{1-2\eps_x}(\Phi)\ge(1-2\eps_x)\theta$ by Theorem~\ref{thm:source}(ii). By (b), $|M|\ge(\frac34-o(1))(1-2\eps_x)\theta\lambda\ge\lambda/2$, so the output is a gate, and by Lemma~\ref{lem:desc}, $(\Gamma+2q)^2+2\log_2(\Gamma+1)+4+C_1\ge(\frac34-o(1))(1-2\eps_x)\theta\lambda$. If $\Gamma\ge\theta\lambda$ the claim holds. Otherwise $\log_2(\Gamma+1)=O(\log\lambda)$, and since $q=O(\log n)$, $\theta\lambda\ge\lambda\ge n^4$ and $\eps_x\to0$, we get $\Gamma\ge(\frac{\sqrt3}2-o(1))\sqrt{\theta\lambda}$.

\emph{Second part.} Let $X'=\lfloor X\rfloor+1\in[2,2^q]$ and $L=\lceil\log_2X'\rceil\le q$, so $2^L<2X'$. The $2^{2^L}\ge2^{X'}$ tables on the first $L$ of $q$ variables (ignoring the others) are distinct functions on $\{0,1\}^q$, and fewer than $2^{X'}$ programs have length below $X'$, each defining at most one of them; so one of them, $h$, has $\K_{\mathrm{tot}}(h)\ge X'>X$. If $L=1$, $h$ is a literal or a constant ($0$ gates). If $L\ge2$, Lemma~\ref{lem:lookup} computes it in depth $3$ with $2^{\lceil L/2\rceil}+2^{\lfloor L/2\rfloor}+1$ gates: $2\cdot2^{L/2}+1<2\sqrt2\sqrt{X'}+1$ for even $L$ and $\frac3{\sqrt2}2^{L/2}+1<3\sqrt{X'}+1$ for odd $L$; and $\sqrt{X'}\le\sqrt{X+1}$. \qed

\paragraph{The consequence stated after Proposition~\ref{prop:route}.} The No side of the reduction rests on the bound $\K_{\mathrm{tot}}(f_E)>X$ with $X=\gamma\theta\lambda/2$ (Lemma~\ref{lem:prog}). On the instances built in Section~\ref{sec:red}, this $X$ satisfies $1\le X\le2^q-1$, because $\gamma\theta\ge1$, $\gamma\le\Delta\le\lambda^{1/4}$, $\theta\le\lambda^{1/4}$ and $q\ge\dN\ge\ell\ge2\log_2\lambda$. By the second part, a gate lower bound that holds for every function on $q$ variables with $\K_{\mathrm{tot}}>X$ is at most $3\sqrt{X+1}+1=(\frac3{\sqrt2}+o(1))\sqrt{\gamma\theta\lambda}$; by the first part, on the branch that builds $f_E$ and with probability at least $1-2/|\varphi|$, every $s$ for which some SYM circuit with at most $s$ gates agrees with $f_E$ (in particular every $s$ for which the Yes side of Theorem~\ref{thm:main} holds) is at least $(\frac{\sqrt3}2-o(1))\sqrt{\theta\lambda}$. So any gap certified from $\K_{\mathrm{tot}}(f_E)>\gamma\theta\lambda/2$ alone is at most $(\sqrt6+o(1))\sqrt\gamma$, and $\sqrt\gamma=\Delta^{\alpha/2}\le(\log_2N)^{\alpha/2}$, as $\Delta\le q=\log_2N$. (Any $X=c\gamma\theta\lambda$ with a fixed $c<\frac34$ works in the same way in Lemma~\ref{lem:prog} and Corollary~\ref{cor:nogates}, and gives $(1-o(1))\sqrt{c\gamma\theta\lambda}$ gates there; we keep $c=\frac12$.)

\section*{Status}
Version 1, December 2026. No formal (Lean) proof accompanies this note. Corrections are posted as new versions of this record.

\section*{AI use statement}
\begin{center}
\begin{tabular}{ll}
Task & AI used\\
\hline
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the work and is responsible for this note. The results and proofs were produced by Claude Opus 5.5 (Anthropic) through Claude Code: the reduction and its walk code, the gate-counted and wire-counted circuits, the average-case form, and the limit of the description-length method. Claude Opus 5.5 wrote the text on gates and Claude Fable 5.2 the text on wires; Claude Sonnet 5.5 applied some repairs. Separate Claude instances and two OpenAI models (gpt-6.2-sol and gpt-6.2-astra, through Codex) re-derived the proofs or read the text, and Claude instances and gpt-6.2-sol searched the literature. A Google Gemini model read an earlier draft. Confirmed corrections were applied. These checks are not peer review.

\end{document}